\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[expansion=false,nopatch=footnote]{microtype}
\usepackage[letterpaper,textwidth=6.50in,textheight=9.05in,centering,headsep=0.28in]{geometry}
\usepackage[bookmarksopen=true,bookmarksnumbered=true]{hyperref}

\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]
\theoremstyle{definition}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Cyl}{\mathcal{C}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\loc}{\mathrm{loc}}

\hypersetup{
	pdftitle={Rigidity and nonflat global minimizers for the two-phase Bernoulli problem},
	pdfauthor={Weihong Xie and Mingfeng Zhao},
	pdfsubject={Free boundary problems and variational methods},
	pdfkeywords={two-phase Bernoulli problem, global minimizer, stability, connected free boundary, rigidity}
}

\title[Two-phase Bernoulli rigidity]{Rigidity and nonflat global minimizers\\
	for the two-phase Bernoulli problem}

\author[W. Xie]{Weihong Xie}
\address{School of Mathematics and Statistics, HNP-LAMA, Central South University, Changsha, Hunan, China}
\email{wh.xie@csu.edu.cn}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu, China.}
\email{mingfengzhao@swufe.edu.cn}


\begin{document}
	
	\begin{abstract}
		We study entire solutions of the two-phase Bernoulli problem with
		$\lambda_+>\lambda_->0$ and at least one two-phase point. In every dimension $n\ge2$, we construct
		a global minimizer  exhibiting exponential growth such that both its positive phase and its free boundary  have infinitely many connected components.
		In $n=2$, every entire classical solution with a connected free
		boundary and a two-phase point is a two-plane, even without stability. In
		$n\ge3$, we construct a global minimizer with quartic growth for which
		both phases and their common free boundary are connected. Both examples
		are stable, their free boundaries are locally real analytic, and every
		zero is a strict two-phase point. 
		
	\end{abstract}
	
	\maketitle
	
	\section{Introduction}\label{sec:intro}
	
	A two-plane solution is affine on each of two complementary half-spaces.
	At a two-phase point, blow-ups of a Bernoulli minimizer have this form.
	Must the entire minimizer also be a two-plane? Without a growth bound,
	the answer is negative in every dimension $n\ge2$. We show that
	for entire classical solutions with a two-phase point, connectedness
	of the free boundary restores rigidity in the plane.
	In higher dimensions, even a connected free boundary and two connected
	phases allow a nonflat minimizer of polynomial growth.
	
	\subsection{The problem}
	Let $n\ge2$ and $\lambda_+>\lambda_->0$. For a bounded open set
	$D\subset\R^n$ and $v\in H^1(D)$, we consider the energy
	\begin{align} \label{eq:energy}
		J_n(v;D):=\int_D\left(|\nabla v|^2+
		\lambda_+^2\ind_{\{v>0\}}+\lambda_-^2\ind_{\{v<0\}}\right)\,dX.
	\end{align}
	
	Throughout the paper, we use the notation
	\begin{align*}
		\Lambda:=\lambda_+^2-\lambda_-^2,\qquad
		Q(q):=\lambda_+^2\ind_{\{q>0\}}+\lambda_-^2\ind_{\{q<0\}},
		\qquad q^\pm:=\max\{\pm q,0\}.
	\end{align*}
	When $n=2$, for simplicity, we write $J(v;D)$ for $J_2(v;D)$.
	
	We say that $U\in H^1_{\loc}(\R^n)$ is a global minimizer of
	\eqref{eq:energy} if for any ball $B$ in $\R^n$, we have
	\begin{align} \label{eq:minimal}
		J_n(U;B)\leq J_n(U+\psi;B)
		\qquad\textnormal{for all $\psi\in H^1_0(B)$.}
	\end{align}
	Notice that in the above definition we do not impose any growth condition
	on $U$ at infinity. Let $$\Omega^+(U):=\{U>0\} \quad\text{and}\quad \Omega^-(U):=\{U<0\}.$$
	A point $P$ is called a two-phase point of $U$ if
	$P\in\partial\Omega^+(U)\cap\partial\Omega^-(U)$. For a minimizer we
	always use its continuous representative.
	
	We write
	\[
	S(U)=\partial\Omega^+(U)\cup\partial\Omega^-(U),\qquad
	\Gamma(U)=\partial\Omega^+(U)\cap\partial\Omega^-(U).
	\]
	Thus $S(U)$ is the full free boundary and $\Gamma(U)$ is its two-phase
	part. When the function is clear we omit its name. In both examples
	we have $S(U)=\Gamma(U)=\{U=0\}$. We use $\Gamma_U$ for this common set.
	
	By a classical solution, we mean a function
	$V\in C(\R^n)\cap H^1_{\loc}(\R^n)$ that is harmonic in each phase.
	Each phase boundary is locally a smooth graph and the phase
	occupies one side of the graph. The function $V$ is $C^1$ up to the graph
	from within that phase. Let $g_\pm=\partial_{\nu_\pm}V^\pm$,
	where $\nu_\pm$ is the unit normal pointing into $\Omega^\pm(V)$. We require
	\[
	g_+^2-g_-^2=\Lambda,\qquad g_\pm\geq\lambda_\pm
	\quad\text{on }\partial\Omega^+(V)\cap\partial\Omega^-(V).
	\]
	At a one-phase point of $\partial\Omega^\pm(V)$,   take
	$g_\pm=\lambda_\pm$. Here we do not assume that either phase or its
	boundary is connected.
	
	A point in $\Gamma(V)$ is a \emph{strict two-phase point} if
	$g_+>\lambda_+$ and $g_->\lambda_-$. Either inequality implies the other
	by the jump condition.
	
	Let $B$ be a ball in $\R^n$ and let $\Phi_t$ be a smooth family of
	diffeomorphisms of $\R^n$ with $\Phi_0=\mathrm{Id}$. Suppose that
	$\Phi_t=\mathrm{Id}$ outside a fixed compact set $K\Subset B$
	for all sufficiently small $|t|$. We call a solution
	$V\in H^1_{\loc}(\R^n)$ \emph{stable} if, for every such ball
	and family, the energy $E(t):=J_n(V\circ\Phi_t^{-1};B)$ satisfies
	\[
	E'(0)=0,\qquad E''(0)\geq0.
	\]
	
	For a unit vector $\nu\in\R^n$ and slopes $\alpha,\beta\ge0$, set
	\begin{align} \label{eq:twoplane}
		H_{\alpha,\beta,\nu}(X):=
		\alpha(X\cdot\nu)^+-\beta(X\cdot\nu)^-.
	\end{align}
	A two-plane solution has the form
	\begin{align} \label{eq:globalplane}
		U(X)=H_{\alpha,\beta,\nu}(X-P)
		\qquad\textnormal{for all $X\in\R^n$,}
	\end{align}
	for some $P\in\R^n$, where the slopes satisfy
	\begin{equation}\label{eq:admissible}
		\alpha\ge\lambda_+,\qquad \beta\ge\lambda_-,\qquad
		\alpha^2-\beta^2=\Lambda .
	\end{equation}
	We ask when \eqref{eq:globalplane} follows from stability, or from
	minimality, if $\Gamma(U)\ne\varnothing$.
	
	\subsection{Main results}
	Our first example has a periodic dependence on one variable. Its
	free boundary has infinitely many components.
	
	\begin{theorem}[Exponential growth]\label{thm:main}
		Let $n\geq2$ and $\lambda_+>\lambda_->0$. Then there exists a
		continuous global minimizer $U$ of \eqref{eq:energy} in $\R^n$
		satisfying the following properties.
		\begin{enumerate}[(I)]
			\item Writing $X=(x,y,z)\in\R^2\times\R^{n-2}$ and omitting $z$ if $n=2$, we have $U(X)=u(x,y)$,
			where $u(x,y+2\pi)=u(x,y)$ for all $(x,y)\in\R^2$.
			Moreover, there exists some constant $M>0$ such that
			\begin{align*}
				\lim_{x\longrightarrow+\infty}\sup_{y\in\R}
				\left|e^{-x}u(x,y)-M\cos y\right|=0.
			\end{align*}
			
			\item The set $\Gamma_U:=\{U=0\}$ is a nonempty, locally real
			analytic hypersurface in $\R^n$ and contains no affine hyperplane.
			Furthermore, we have
			\begin{align*}
				\partial\Omega^+(U)=\Gamma_U=\partial\Omega^-(U).
			\end{align*}
			
			\item $U$ is harmonic in $\Omega^+(U)$ and $\Omega^-(U)$ and is
			smooth up to $\Gamma_U$ from both sides. Let $\nu_\pm$ be the unit
			normal vectors pointing into $\Omega^\pm(U)$, respectively, and
			let $g_\pm:=\partial_{\nu_\pm}U^\pm$. Then we have
			\begin{align*}
				g_+>\lambda_+,\qquad g_->\lambda_-,
				\qquad\textnormal{and}\qquad g_+^2-g_-^2=\lambda_+^2-\lambda_-^2
				\quad\textnormal{on $\Gamma_U$.}
			\end{align*}
			\item Both $\Omega^+(U)$ and $\Gamma_U$ have infinitely many connected
			components.
		\end{enumerate}
	\end{theorem}
	
	We next assume that the full free boundary is connected. We impose
	no connectedness assumption on the phases.
	
	\begin{theorem}[Planar rigidity]\label{thm:planar}
		Let $U$ be an entire classical solution in $\R^2$. Assume that
		$S(U)$ is connected and $\Gamma(U)\ne\varnothing$. Then for every
		$P\in\Gamma(U)$ there is a unit vector $\nu$ and a pair of slopes
		satisfying \eqref{eq:admissible} such that \eqref{eq:globalplane}
		holds. No stability or growth assumption is needed.
	\end{theorem}
	
	In dimension three we use the harmonic polynomial
	\begin{equation}\label{eq:model4}
		P_4(y)=\frac35|y|^4-\sum_{i=1}^3 y_i^4,\qquad H_4(y)=P_4(y)-1 .
	\end{equation}
	We will construct a minimizer close to $M H_4$ whose free boundary
	is homeomorphic to the connected level surface $\{P_4=1\}$.
	
	\begin{theorem}[Quartic growth]\label{thm:quartic}
		Let $n\ge3$ and write $X=(y,z)\in\R^3\times\R^{n-3}$, omitting
		$z$ when $n=3$. For every sufficiently large $M$ there is a global
		minimizer $U(X)=u(y)$ of \eqref{eq:energy} with the following properties.
		\begin{enumerate}[(I)]
			\item There is a constant $C$ independent of $M$ such that
			\[
			\sup_{y\in\R^3}|u(y)-M H_4(y)|\le C .
			\]
			\item Both phases are path connected. Their common boundary
			\[
			\Gamma_U=\{U=0\}=\partial\Omega^+(U)=\partial\Omega^-(U)
			\]
			is a nonempty, path connected, locally real analytic hypersurface.
			It is not an affine hyperplane.
			\item The function $U$ is harmonic in each phase and smooth up to
			$\Gamma_U$ from both sides. At every point of $\Gamma_U$ we have
			\[
			g_+^2-\lambda_+^2=g_-^2-\lambda_-^2>0 .
			\]
		\end{enumerate}
	\end{theorem}
	
	\begin{corollary}\label{cor:stable-nonflat}
		The minimizers in Theorems~\ref{thm:main} and~\ref{thm:quartic}
		are entire stable classical solutions. Neither is a two-plane.
		Thus stability alone does not imply two-plane rigidity in any
		dimension $n\ge2$. For $n\ge3$ the same conclusion holds even with
		connected phases, a connected free boundary and polynomial growth.
	\end{corollary}
	
	\begin{proof}
		Parts~\textup{(II)} and~\textup{(III)} of both theorems give the
		classical conditions at every boundary point. There are no one-phase
		points. Lemma~\ref{lem:stability} below gives stability for every global
		minimizer. The zero set of \eqref{eq:globalplane} is an affine
		hyperplane since the two slopes are positive. Part~\textup{(II)}
		of each theorem excludes this possibility.
	\end{proof}
	
	\begin{remark}[Two-plane blow-ups and global nonflatness]
		\label{rem:two-plane-blowups}
		For either example, fix $P\in\Gamma_U$ and let $\nu=\nu_+(P)$ point into $\{U>0\}$.
		The blow-up of $U$ at $P$ is unique. More precisely, as $r\to0^+$,
		\[
		\frac{U(P+rX)}{r}\longrightarrow
		g_+(P)(X\cdot\nu)^+-g_-(P)(X\cdot\nu)^-
		=H_{g_+(P),g_-(P),\nu}(X)
		\]
		locally uniformly in $\R^n$. In the original two or three variables
		this follows from \eqref{eq:blow} and Proposition~\ref{prop:analytic}.
		For any $R>0$, apply \eqref{eq:blow} at scale $rR$ to $X/R$ and
		multiply by $R$ to obtain uniform convergence on $B_R(0)$.
		The function is independent of any extra variables and the corresponding
		normal components vanish. The zero set of the limit is the tangent
		hyperplane to $\Gamma_U$ at $P$, translated to the origin.
		Thus each blow-up is a two-plane solution, although the entire
		minimizer is nonflat.
	\end{remark}
	
	\begin{remark}
		Taking $y=0$ and $y=\pi$ in (I) of Theorem~\ref{thm:main},
		respectively, we obtain
		\begin{align*}
			\lim_{x\longrightarrow+\infty}\frac{u(x,0)}{e^x}=M,
			\qquad\textnormal{and}\qquad
			\lim_{x\longrightarrow+\infty}\frac{u(x,\pi)}{e^x}=-M.
		\end{align*}
		The first limit rules out linear growth at infinity. Moreover,
		$\displaystyle\lim_{x\longrightarrow+\infty}
		\frac{u(x,0)-u(x,\pi)}{\pi}=+\infty$. Hence $U$ is not globally
		Lipschitz continuous.
	\end{remark}
	
	\begin{remark}
		When $n=2$, (II) of Theorem~\ref{thm:main} implies that $\{u=0\}$
		contains no straight line. When $n\geq3$, for any $(x_0,y_0)$
		satisfying $u(x_0,y_0)=0$, we have
		\begin{align*}
			\{(x_0,y_0)\}\times\R^{n-2}\subseteq\Gamma_U.
		\end{align*}
		Thus $\Gamma_U$ contains affine subspaces of dimension $n-2$.
	\end{remark}
	
	\subsection{Previous work}
	
	The variational theory of the one-phase Bernoulli problem was developed
	by Alt and Caffarelli~\cite{AC}. On the other hand,  Alt, Caffarelli and Friedman~\cite{ACF}
	studied the two-phase problem and the jump in the squared normal
	derivative. Their work on jets~\cite{Jets1,Jets2} treats two fluids
	with one or two free boundaries.
	The value of $Q$ at zero matters for minimality. For $p=2$, the
	functional considered by Dipierro and Karakhanyan~\cite{DK1,DK2} is
	\begin{align*}
		\int_D\left(|\nabla v|^2+\lambda_+^2\ind_{\{v>0\}}
		+\lambda_-^2\ind_{\{v\leq0\}}\right)\,dX
		=J_n(v;D)+\lambda_-^2|D\cap\{v=0\}|.
	\end{align*}
	Even if the zero set of $U$ has measure zero, the zero set of $U+\psi$
	may have positive measure. Hence one has to take this possibility into
	account in proving \eqref{eq:minimal}.
	
	For almost minimizers with bounded phase weights, David and
	Toro~\cite{DT} proved local Lipschitz continuity. If both weights
	are also continuous and bounded below by a positive constant,
	each phase boundary is locally uniformly rectifiable. Apply
	\cite[Theorem~4.3]{DET} first to $U$, then to $-U$ with the weights
	interchanged. The Lipschitz estimate extends to symmetric,
	uniformly elliptic, H\"older continuous matrices in the Dirichlet
	integral~\cite{DEST1}.
	
	For a related energy with generalized Orlicz growth, Leone, Scilla,
	Solombrino and Verde~\cite{LSSV} charge the smaller
	phase cost on the zero set. Under their structural assumptions, they
	obtain Lipschitz continuity in a sufficiently small interior ball
	$B_r(X_0)$ if the smaller of the two phase densities in $B_r(Z)$ is
	sufficiently small for every free boundary point $Z\in B_{3r/4}(X_0)$.
	
	For the functional \eqref{eq:energy}, by the results of De Philippis,
	Spolaor and Velichkov~\cite{DPSV},
	we know that a local minimizer $U$ is locally Lipschitz continuous and
	both $\partial\Omega^+(U)$ and $\partial\Omega^-(U)$ are $C^{1,\eta}$
	graphs in a neighborhood of any two-phase point $P$, for some
	$0<\eta<1$. Moreover, any
	blow-up limit of $\displaystyle\frac{U(P+rX)}r$ as $r\longrightarrow0^+$
	is of the form \eqref{eq:twoplane}, with slopes satisfying \eqref{eq:admissible}.
	
	There is also a vectorial version of the problem. In the scalar case,
	the pair $(U^+,U^-)$ satisfies $U^+U^-=0$ and
	$|\nabla U|^2=|\nabla U^+|^2+|\nabla U^-|^2$ almost everywhere.
	Siclari and Velichkov~\cite[Theorem~1.2]{SiV} studied minimizers with
	a vector-valued function for each phase and positive phase costs.
	At almost every point at most one function is nonzero. They proved that no
	three phases meet in the interior and that both free boundaries are
	locally $C^{1,\eta}$ graphs where two phases meet.
	
	In the plane, Spolaor and Velichkov~\cite{SV} used an epiperimetric
	inequality to prove uniqueness of the blow-up at each two-phase point.
	For planar Lipschitz almost minimizers satisfying the coefficient,
	weight and phase equation assumptions of~\cite[Theorem~1.5]{STV},
	Spolaor, Trey and Velichkov~\cite[Proposition~4.7, (TP)]{STV} proved
	uniqueness and a power rate of convergence.
	
	The two boundary graphs may separate near a point of contact. A
	\emph{branch point} is a two-phase point in the closure of the interior
	of $\{U=0\}$. For $\lambda_+=\lambda_-=1$, David, Engelstein, Smit Vega
	Garcia and Toro~\cite[Theorem~1.2]{DEST2} constructed planar minimizers
	with branch points. For the same unit weights, De Philippis, Spolaor
	and Velichkov~\cite[Theorem~1.6]{DPSV2} studied the shape of cusps
	in the plane under a symmetry assumption.
	
	For constant positive weights, Ferreri, Spolaor and
	Velichkov~\cite[Theorem~1.1]{FSV} proved local finiteness of the
	branching set for planar solutions with $C^{1,\eta}$ phase boundaries
	and $C^{1,\eta}$ regularity up to them from each side. These local
	regularity assumptions hold near two-phase points of minimizers
	by~\cite{DPSV} and boundary regularity for harmonic functions.
	In any dimension, suppose that the zero set of a sign-changing
	minimizer contains an analytic graph separating the phases in a ball.
	Under this condition, the same authors~\cite[Theorem~1.6]{FSVsep}
	proved that either the minimizer is harmonic in the ball or its
	branching set there has Hausdorff dimension at most $n-2$.
	For a related one-sided problem with two ordered functions, see
	\cite{FV} and~\cite[Theorem~1.4]{FSVmem}.
	
	For a local minimizer of \eqref{eq:energy}, let $\Gamma_0$ be the
	set of two-phase points at which the inward normal derivatives of
	$U^+$ and $U^-$ equal $\lambda_+$ and $\lambda_-$, respectively. Each branch point
	belongs to $\Gamma_0$. Indeed, one can approach it along each
	one-phase boundary, where the corresponding normal derivative is
	$\lambda_\pm$, and use continuity up to the boundary
	\cite[Definition~1.1 and pp.~2--3]{Terracini}.
	
	Terracini~\cite[Definitions~1.2 and~1.6, Corollary~1.7]{Terracini}
	studied the following subset of $\Gamma_0$. At $q_0\in\Gamma_0$,
	take $q_0$ as the origin and the common tangent plane as $\{x_n=0\}$.
	Choose $e_n$ to point into the positive phase.
	Use the signed level $t=U/\lambda_\pm$ in the respective phases.
	Write $x_n=h(x',t)$ for the height of that level. The frequency
	$N_{q_0}(0+)$ measures the order of the deviation $h(x',t)-t$.
	If it is defined and less than $2$, it equals $3/2$. Near such a point, $\Gamma_0$
	coincides with the branching set and is a $C^{1,1/2}$ submanifold
	of dimension $n-2$.
	
	Write $f_\pm(x')=h(x',0^\pm)$. Where $f_-<f_+$, let $q$ be a
	nearest point of $\Gamma_0$ to $X_+=(x',f_+(x'))$ and set
	$\rho=|X_+-q|$. In the above coordinates, Terracini's expansion
	\cite[Theorem~1.5 and Corollary~1.11]{Terracini} gives
	\begin{align*}
		f_+(x')-f_-(x')=c^\sharp(q)\rho^{3/2}
		\bigl(1+O(\rho^\gamma)\bigr)
	\end{align*}
	for some $\gamma>0$, where $c^\sharp$ is positive and H\"older continuous.
	Both constructions in this paper give strict inequalities at every zero.
	Thus $\Gamma_0$ is empty and there are no branch points in these examples.
	
	For the regularity of a common free boundary, see
	Caffarelli~\cite{C1,C2} and the book of Caffarelli and Salsa~\cite{CS}.
	Caffarelli~\cite{C3} also studied existence and compactness.
	De Silva, Ferrari and Salsa treated distributed sources~\cite{DFS1},
	fully nonlinear equations~\cite{DFS2} and equations in divergence
	form~\cite{DFS4}. We use their higher regularity result~\cite{DFS}
	in Section~\ref{sec:contact}.
	
	Suppose that $U$ is a global minimizer of \eqref{eq:energy} and
	$P\in\Gamma(U)$.
	Taking $p=2$ in Bayrami~\cite[Theorem~1.1(i)]{B}, we know that
	\eqref{eq:globalplane} holds provided that $U$ is globally
	Lipschitz continuous. For the $p$-Laplace operator, Bayrami and
	Fotouhi~\cite[Theorem~1.1]{BF} proved two-plane rigidity for
	globally Lipschitz viscosity solutions of their problem in $\R^n$
	having an interior two-phase point. This means that the zero set
	has measure zero in some ball about a two-phase point.
	
	For the corresponding minimizers, Bayrami and Fotouhi~\cite{BFreg}
	proved local Lipschitz continuity. They also proved that both phase
	boundaries are locally $C^{1,\eta}$ graphs near a two-phase point
	if, after rescaling at that point, the minimizer is sufficiently
	close in $L^\infty(B_1)$ to an admissible two-plane with slopes in
	the prescribed range. Lewis and Nystr\"om~\cite{LN1,LN2} studied
	the local regularity of Lipschitz and flat interfaces for two-phase
	problems governed by the $p$-Laplace operator. Ferrari and
	Lederman~\cite{FL} treated flat interfaces for the $p(x)$-Laplacian
	with a nonzero right hand side.
	
	For quasilinear energies with $F\in C^{2,1}([0,\infty))$ satisfying
	\cite[(1.1)--(1.2)]{CHW}, Chen, He and Wang~\cite[Theorem~1.3]{CHW}
	classified globally Lipschitz minimizers in $\R^n$. They obtained
	a two-plane when the origin is a two-phase point and the zero set
	has measure zero in every ball.
	
	For a global minimizer of \eqref{eq:energy} with
	$\varnothing\ne\{U=0\}=\Gamma(U)$, a linear growth bound also implies
	two-plane rigidity. We give the rescaling argument
	in Section~\ref{sec:contact} using the gradient estimate and the
	classification theorem of De Silva and Savin~\cite{DSgrad,DS}.
	
	\subsection{Ideas of the proofs and organization of the paper}
	
	To prove Theorem~\ref{thm:main}, we first consider the
	harmonic function $H(x,y):=x+e^x\cos y$. Since
	\begin{align*}
		|\nabla H(x,y)|^2=1+2e^x\cos y+e^{2x}
		=(e^x-1)^2+2e^x(1+\cos y),
	\end{align*}
	we have $\nabla H(0,\pi)=0$, while $|\nabla H(x,y)|\geq e^x-1$
	for all $x>1$. The main idea is to find a global minimizer of the form
	\begin{align*}
		u(x,y)=M(H(x,y)-t)+\frac{c}{M}x^++w(x,y)
	\end{align*}
	such that $u(x,y)<0$ for all $x\leq1$ and $y\in\R$. For this purpose
	we shall choose $c>0$ sufficiently small and then take $M$ sufficiently
	large. The constant $t$ and the function $w$ will be determined
	simultaneously by a minimization problem. In fact, as we shall see
	in \eqref{eq:test}, for $w=0$ and $t=T$ sufficiently large, the
	decrease in the phase cost relative to $q_0$ of Section~\ref{sec:exponential} is at least
	$\frac{\pi\Lambda}{2}\log T-4\pi\Lambda$, whereas the additional
	linear term in the functional is $4\pi cT$. By first choosing $T$
	large and then choosing $c$ small, we shall obtain $t>5$ for any
	minimizer $(t,w)$.
	
	Since $H$ is periodic in $y$ with period $2\pi$, we first minimize
	a relative energy on the infinite cylinder. An important point is
	to show that the resulting function is a minimizer with respect to
	arbitrary perturbations in $\R^2$. For periodic surface energies,
	see Caffarelli and de la Llave~\cite{CdlL}. Abedin and Feldman~\cite{AF}
	studied two-phase minimizers with periodic coefficients.
	Here the coefficients are constant and the periodicity comes from $H$.
	We adapt the period doubling argument of Petrosyan and
	Valdinoci~\cite[(8.3) and Propositions~8.3 and~8.5]{PV}.
	If $v$ has period $2\ell$ in $y$, the minimum and maximum of $v(x,y)$
	and $v(x,y+\ell)$ have period $\ell$. The sum of their energies on
	$I\times(0,\ell)$ is exactly the energy of $v$ on $I\times(0,2\ell)$
	for each bounded interval $I$.
	
	Another difficulty is to show that both phases meet at each zero of
	$u$. For any $s>0$, let $a_\pm(s):=\sqrt{s^2+\lambda_\pm^2}$. Since
	\begin{align*}
		a_+(s)^2-\lambda_+^2=s^2=a_-(s)^2-\lambda_-^2,
	\end{align*}
	we can compare $\displaystyle\frac{u^+}{a_+(s)}-\frac{u^-}{a_-(s)}$
	with its harmonic replacement even when the zero set of $u$ has positive
	measure. This observation will play an important role in the proof
	of Proposition~\ref{prop:criterion}.
	
	In the plane, connectedness determines the side of a boundary curve
	occupied by each phase component. Conformal maps and the Koebe
	distortion theorem give $|\nabla u|\ge\lambda_\pm$ in each phase.
	We combine the jump condition with the Hopf lemma to study the
	strict two-phase points. A logarithmic cutoff then forces the gradients
	to be constant.
	
	For the quartic example we work in $\R^3$. The set where $|H_4|\le1$
	has finite volume. This allows us to minimize a relative energy using
	the Sobolev inequality. We compare the result with $M H_4$ and apply
	the same local estimate as in the periodic construction. Along each trajectory of
	$\dot X=\nabla H_4(X)/|\nabla H_4(X)|^2$, the minimizer increases
	at a rate of at least $127M/256$ throughout $|H_4|\le1/2$.
	It crosses zero exactly once in this band. This gives a homeomorphism between the model surface
	and the free boundary.
	
	Section~\ref{sec:contact} gives the common estimates, the regularity
	argument, and the proofs of stability and extension to higher dimensions.
	Section~\ref{sec:exponential} proves Theorem~\ref{thm:main}.
	Section~\ref{sec:planar} proves Theorem~\ref{thm:planar}, and
	Section~\ref{sec:quartic} proves Theorem~\ref{thm:quartic}.

	\section{Preliminaries and a criterion for strict two-phase contact}\label{sec:contact}
	
	\subsection{Local minimality}
	Let $U$ be a global minimizer of \eqref{eq:energy}.
	
	The restriction of $U$ to each ball $B$ is a local minimizer in the
	sense of~\cite{DPSV}.
	Indeed, let $O\Subset B$ be open and let $\psi\in H^1(B)$ vanish almost
	everywhere in $B\setminus O$. Choose $\chi\in C_c^\infty(B)$ equal to one on $\overline O$.
	Then $\psi=\chi\psi\in H^1_0(B)$ by smooth approximation in $H^1(B)$.
	By the truncation formulas~\cite[Theorem~2.3 and Remarks~2.4]{K},
	\begin{align*}
		\nabla\psi=\nabla\psi^+-\nabla\psi^-
		=\big(\ind_{\{\psi>0\}}+\ind_{\{\psi<0\}}\big)\nabla\psi
		\qquad\textnormal{a.e. in $B$.}
	\end{align*}
	Thus $\nabla\psi=0$ almost everywhere in $B\setminus O$, even if
	$|\partial O|>0$. By \eqref{eq:minimal},
	\begin{align} \label{eq:local}
		J_n(U+\psi;O)-J_n(U;O)=J_n(U+\psi;B)-J_n(U;B)\geq0.
	\end{align}
	
	Thus we may use the local theory of~\cite{DPSV}. In particular, $U$
	is locally Lipschitz and harmonic in each phase. In the next three
	subsections we give a quantitative test for contact that starts
	with a single ball. The test does not assume that the zero set
	has measure zero.
	
	\subsection{Comparison with a harmonic function}
	
	The two constructions use the same local estimate. Let $n\geq2$ and
	$L=\lambda_+$. Let $u$ minimize $J_n$ in a ball $B\subset\R^n$ with its
	own boundary values. Extending perturbations by zero shows that $u$
	also minimizes in every smaller ball contained in $B$. For $s>0$ put
	\[
	a_\pm(s):=\sqrt{s^2+\lambda_\pm^2},\qquad
	v_s:=\frac{u^+}{a_+(s)}-\frac{u^-}{a_-(s)} .
	\]
	Then $a_+(s)^2-\lambda_+^2=a_-(s)^2-\lambda_-^2=s^2$, so
	$a_+(s)^2-a_-(s)^2=\Lambda$. We use the common value $s^2$ to
	compare $v_s$ with its harmonic replacement. For a ball $B$ and a unit
	vector $e\in\mathbb S^{n-1}$, write
	\[
	(f)_B:=\frac1{|B|}\int_B f,\qquad
	\|f\|_{B,2}:=\left(\frac1{|B|}\int_B |f|^2\right)^{1/2},
	\qquad \delta(s,e,B):=\|\nabla v_s-e\|_{B,2}.
	\]
	
	\begin{lemma}\label{lem:harmoniccomparison}
		Let $h$ be harmonic in $B$ with $h-v_s\in H^1_0(B)$. For every
		$e\in\mathbb S^{n-1}$,
		\begin{equation}\label{eq:proximity}
			\|\nabla(v_s-h)\|_{B,2}
			\leq\frac{L}{s}\|\nabla h-e\|_{B,2}
			\leq\frac{L}{s}\delta(s,e,B).
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		For $q\in\R$ define
		\[
		T_s(q):=a_+(s)q^+-a_-(s)q^-,\qquad
		S_s(q):=a_+(s)^2q^+-a_-(s)^2q^- .
		\]
		Then $T_s(v_s)=u$. For $v\in H^1(B)$ we claim that almost everywhere in $B$,
		\begin{equation}\label{eq:square}
			|\nabla T_s(v)|^2+Q(T_s(v))
			=(s^2+Q(v))|\nabla v-e|^2+2e\cdot\nabla S_s(v)-s^2 .
		\end{equation}
		On $\{\pm v>0\}$ the right-hand side is
		\begin{align*}
			&a_\pm(s)^2\bigl(|\nabla v|^2-2e\cdot\nabla v+1\bigr)
			+2a_\pm(s)^2 e\cdot\nabla v-s^2\\
			&\qquad=a_\pm(s)^2|\nabla v|^2+\lambda_\pm^2
			=|\nabla T_s(v)|^2+Q(T_s(v)).
		\end{align*}
		By the truncation formulas in~\cite[Theorem~2.3 and Remarks~2.4]{K},
		$\nabla v=\nabla T_s(v)=\nabla S_s(v)=0$ almost everywhere on $\{v=0\}$.
		As $Q(0)=0$ and $s^2|e|^2-s^2=0$, the identity also holds there,
		even if this set has positive measure.
		
		Write $B=B_r(X)$. Given $w\in H^1(B)$, let
		$w_\tau(\omega)=w(X+\tau r\omega)$ for almost every
		$(\tau,\omega)\in(1/2,1)\times\mathbb S^{n-1}$. In polar
		coordinates, $\tau\mapsto w_\tau$ belongs to
		$H^1((1/2,1);L^2(\mathbb S^{n-1}))$. Indeed,
		$\partial_\tau w_\tau=r\nabla w(X+\tau r\omega)\cdot\omega$
		and the polar weight $\tau^{n-1}$ is bounded above and below by
		positive constants on this interval. By smooth approximation, the
		value at $\tau=1$ of the continuous representative is the trace $w_1$.
		For $F=T_s$ or $S_s$,
		\[
		\|(F(w))_\tau-F(w_1)\|_{L^2(\mathbb S^{n-1})}
		\leq\operatorname{Lip}(F)\|w_\tau-w_1\|_{L^2(\mathbb S^{n-1})}
		\longrightarrow0\qquad\text{as }\tau\to1^- .
		\]
		Thus $F$ commutes with taking traces. Since $h-v_s\in H^1_0(B)$, we have
		\[
		T_s(h)-u=T_s(h)-T_s(v_s)\in H^1_0(B),\qquad
		S_s(h)-S_s(v_s)\in H^1_0(B).
		\]
		Approximating the latter difference in $H^1(B)$ by functions in
		$C_c^\infty(B)$ gives
		\[
		\int_B e\cdot\nabla\bigl(S_s(h)-S_s(v_s)\bigr)=0 .
		\]
		By minimality, $J_n(T_s(v_s);B)=J_n(u;B)\leq J_n(T_s(h);B)$.
		Applying \eqref{eq:square} to $v_s$ and $h$ gives
		\begin{align*}
			s^2\int_B|\nabla v_s-e|^2
			&\leq\int_B(s^2+Q(v_s))|\nabla v_s-e|^2\\
			&\leq\int_B(s^2+Q(h))|\nabla h-e|^2\\
			&\leq(s^2+L^2)\int_B|\nabla h-e|^2 .
		\end{align*}
		Since $h(Y)-e\cdot Y$ is harmonic in $B$ and $v_s-h\in H^1_0(B)$,
		we have $\int_B(\nabla h-e)\cdot\nabla(v_s-h)=0$. Hence
		\[
		\delta(s,e,B)^2
		=\|\nabla(v_s-h)\|_{B,2}^2+\|\nabla h-e\|_{B,2}^2 .
		\]
		Combining these two estimates gives
		\[
		s^2\|\nabla(v_s-h)\|_{B,2}^2
		\leq L^2\|\nabla h-e\|_{B,2}^2
		\leq L^2\delta(s,e,B)^2 ,
		\]
		which proves \eqref{eq:proximity}.
	\end{proof}
	
	\subsection{Decay of the gradient error on smaller balls}
	
	If $s$ is large, Lemma~\ref{lem:harmoniccomparison} allows us to
	approximate $\nabla v_s$ on a smaller ball by $\nabla h(X)$. The length
	of this vector may differ from one, so we adjust both $s$ and $e$.
	
	\begin{lemma}\label{lem:decay}
		Let $B=B_r(X)$ and set
		\[
		C_n:=4n^{3/2}2^n,\qquad
		\rho:=\min\left\{2^{-8},\frac{3}{16C_n}\right\},\qquad
		K:=8\rho^{-n/2},\qquad C_1:=\frac{10}{3}.
		\]
		If $s\geq KL$ and $\delta:=\delta(s,e,B)\leq1/4$, then there exist
		$s'>0$ and $e'\in\mathbb S^{n-1}$ such that
		\begin{equation}\label{eq:decay}
			\delta(s',e',B_{\rho r}(X))\leq\tfrac12\delta,\qquad
			\left|\log\frac{s'}s\right|+|e'-e|\leq C_1\delta .
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		Let $h$ be the harmonic replacement of $v_s$ in $B$. It exists by the
		Lax--Milgram theorem and is smooth in $B$ by Weyl's lemma. Put
		$p=\nabla h(X)$ and $q=\nabla h-e$. The mean value property and
		Lemma~\ref{lem:harmoniccomparison} give
		\[
		|p-e|=|(q)_B|\leq\|q\|_{B,2}\leq\delta .
		\]
		For $Y\in B_{3r/4}(X)$ we have $B_{r/4}(Y)\subset B$. Hence
		\[
		|q(Y)|=|(q)_{B_{r/4}(Y)}|
		\leq\left(\frac{|B|}{|B_{r/4}|}\right)^{1/2}\|q\|_{B,2}
		\leq 2^n\delta .
		\]
		For $Y\in B_{r/2}(X)$ apply the mean value property to $\nabla q_i$ and
		integrate by parts. With $\nu$ the outer normal of $B_{r/4}(Y)$, we find
		\begin{align*}
			|\nabla q_i(Y)|
			&=\left|\frac{1}{|B_{r/4}|}\int_{\partial B_{r/4}(Y)} q_i\,\nu\,dS\right|\\
			&\leq\frac{4n}{r}\sup_{B_{3r/4}(X)}|q_i|
			\leq\frac{4n\,2^n}{r}\,\delta,\qquad 1\leq i\leq n .
		\end{align*}
		Summing the squares gives $r\sup_{B_{r/2}(X)}|D^2h|\leq C_n\delta$.
		Write $B'=B_{\rho r}(X)$. Since $|B'|=\rho^n|B|$, \eqref{eq:proximity} gives
		\begin{align}
			\|\nabla v_s-p\|_{B',2}
			&\leq\rho^{-n/2}\|\nabla(v_s-h)\|_{B,2}
			+\rho r\sup_{B_{r/2}(X)}|D^2h|\notag\\
			&\leq\left(\rho^{-n/2}\frac{L}{s}+C_n\rho\right)\delta .
			\label{eq:small}
		\end{align}
		
		Let $b=|p|$. Since $|b-1|\leq |p-e|\leq\delta\leq1/4$, we have
		$3/4\leq b\leq5/4$. Set $e'=p/b$ and $s'=sb$. Then
		\[
		\left|\log\frac{s'}s\right|=|\log b|
		\leq\tfrac43 |b-1|\leq\tfrac43\delta,\qquad
		|e'-e|\leq |1-b|+|p-e|\leq2\delta .
		\]
		This gives the second inequality in \eqref{eq:decay} since
		$4/3+2=10/3$.
		
		For the first inequality, let $m_\pm=a_\pm(s)/a_\pm(sb)$. Then
		\begin{align*}
			m_\pm &\leq\max\{1,b^{-1}\}\leq\tfrac43,\\
			b^2m_\pm^2-1
			&=\frac{b^2(s^2+\lambda_\pm^2)}{s^2b^2+\lambda_\pm^2}-1
			=\frac{\lambda_\pm^2(b^2-1)}{s^2b^2+\lambda_\pm^2}.
		\end{align*}
		Dividing by $bm_\pm+1$, we obtain
		\[
		|bm_\pm-1|
		=\frac{\lambda_\pm^2|b^2-1|}{(bm_\pm+1)(s^2b^2+\lambda_\pm^2)}
		\leq\frac{L^2(b+1)}{s^2b^2}|b-1|
		\leq4\left(\frac Ls\right)^2\delta .
		\]
		Let $m=m_\pm$ on $\{\pm u>0\}$ and $m=m_+$ on $\{u=0\}$. Both
		$\nabla v_{s'}$ and $\nabla v_s$ vanish almost everywhere on $\{u=0\}$.
		The truncation formulas give $\nabla v_{s'}=m\nabla v_s$ almost everywhere
		in $B$. Since $p=be'$, we get
		\[
		\nabla v_{s'}-e'=m(\nabla v_s-p)+(bm-1)e'.
		\]
		Now $C_n\rho\leq3/16$, $K\rho^{n/2}=8$ and $K\geq2^{11}$. Using
		\eqref{eq:small} and $s\geq KL$ gives
		\begin{align*}
			\delta(s',e',B')
			&\leq\tfrac43\|\nabla v_s-p\|_{B',2}
			+4\left(\frac Ls\right)^2\delta\\
			&\leq\left(\frac{4 C_n\rho}{3}+\frac{4L}{3\rho^{n/2}s}
			+4\frac{L^2}{s^2}\right)\delta\\
			&\leq\left(\frac14+\frac16+2^{-20}\right)\delta\leq\frac12\delta .
		\end{align*}
		In dimension two, $2^n=4$, $4n\,2^n=32$ and
		$C_2=32\sqrt2\leq48$. Thus $\rho=2^{-8}$, $K=2^{11}$, and the
		coefficient in the second line is at most $64\rho+4L/(3\rho s)+4L^2/s^2$.
	\end{proof}
	
	\subsection{Iteration and a criterion for two-phase contact}
	
	We first control the gradient at an arbitrary center $X$. At a zero
	of $u$, this estimate also determines the slopes and direction of the
	two-plane limit.
	
	\begin{proposition}\label{prop:criterion}
		Let $u$ minimize $J_n$ in $B_{r_0}(X)$. Take $\rho,K$ as in
		Lemma~\ref{lem:decay}. Suppose that $e_0\in\mathbb S^{n-1}$ and
		$s_0>0$ satisfy
		\[
		s_0\geq2KL,\qquad
		\delta_0:=\delta(s_0,e_0,B_{r_0}(X))\leq\frac1{64}.
		\]
		Set $r_j=\rho^jr_0$ and $B_j=B_{r_j}(X)$. There exist $s_j>0$
		and $e_j\in\mathbb S^{n-1}$, with limits $s_*$ and $e_*$, such that
		\begin{align*}
			\delta_j:=\delta(s_j,e_j,B_j)&\leq 2^{-j}\delta_0,\\
			\sum_{j=0}^\infty
			\left(\left|\log\frac{s_{j+1}}{s_j}\right|+|e_{j+1}-e_j|\right)
			&\leq8\delta_0\leq\tfrac18 .
		\end{align*}
		In particular, $s_0/2\leq s_*\leq2s_0$, $|e_*|=1$ and
		$|e_*-e_0|\leq1/8$. Moreover,
		\begin{equation}\label{eq:criterion-grad}
			\|\nabla v_{s_*}-e_*\|_{B_j,2}\leq C2^{-j}\delta_0,\qquad
			\lim_{r\downarrow0}\|\nabla v_{s_*}-e_*\|_{B_r(X),2}=0 .
		\end{equation}
		If $u$ is locally Lipschitz near $X$ and $u(X)=0$, then
		\begin{equation}\label{eq:blow}
			\lim_{r\downarrow0}\frac{u(X+rY)}{r}
			=a_+(s_*)(e_*\cdot Y)^+-a_-(s_*)(e_*\cdot Y)^-
		\end{equation}
		uniformly for $|Y|\leq1$. In particular, $X$ is a two-phase point
		and both limiting slopes strictly exceed the corresponding thresholds.
	\end{proposition}
	
	\begin{proof}
		\emph{Iteration.} The initial bounds allow us to apply
		Lemma~\ref{lem:decay} at $j=0$. Suppose we have applied it for
		$j=0,\ldots,N-1$ with $N\geq1$. By \eqref{eq:decay},
		$\delta_j\leq2^{-j}\delta_0$ for $0\leq j\leq N$. Since $C_1=10/3<4$,
		\begin{align*}
			\left|\log\frac{s_N}{s_0}\right|+|e_N-e_0|
			&\leq\sum_{j=0}^{N-1}
			\left(\left|\log\frac{s_{j+1}}{s_j}\right|+|e_{j+1}-e_j|\right)\\
			&\leq C_1\delta_0\sum_{j=0}^{N-1}2^{-j}
			\leq 8\delta_0\leq\tfrac18<\log2 .
		\end{align*}
		Thus $s_N\geq e^{-1/8}s_0>s_0/2\geq KL$ and $\delta_N\leq1/4$.
		The lemma applies at $j=N$, which proves the induction. Letting
		$N\to\infty$ gives the claimed bound for the series. Both
		$\{\log s_j\}$ and $\{e_j\}$ are Cauchy sequences, and their limits
		$\log s_*$ and $e_*$ satisfy the stated bounds. Summing the increments
		from $j$ to infinity gives
		\begin{equation}\label{eq:tailseries}
			\left|\log\frac{s_*}{s_j}\right|+|e_*-e_j|
			\leq C_1\delta_0\sum_{i=j}^\infty2^{-i}
			=2C_1\,2^{-j}\delta_0 .
		\end{equation}
		
		The same induction would keep $s_j\geq s_0/2$ under the weaker bound
		$\delta_0\leq1/16$, since $2C_1/16=5/12<\log 2$. We use $1/64$
		to obtain the direction estimate $|e_*-e_0|\leq1/8$ as well.
		
		\emph{Passage to the limiting slopes.} For $s>0$ we have
		\[
		0<\frac{d\log a_\pm(s)}{d\log s}
		=\frac{s^2}{s^2+\lambda_\pm^2}\leq1 .
		\]
		Use the mean value theorem in the variable $\log s$, \eqref{eq:tailseries}
		and $e^z-1\leq2z$ for $0\leq z\leq\log2$. This gives
		\[
		\left|\frac{a_\pm(s_j)}{a_\pm(s_*)}-1\right|
		\leq \exp\left(\left|\log\frac{s_*}{s_j}\right|\right)-1
		\leq 4C_1\,2^{-j}\delta_0 .
		\]
		On $\{\pm u>0\}$ we have
		$\nabla v_{s_*}=(a_\pm(s_j)/a_\pm(s_*))\nabla v_{s_j}$ almost everywhere.
		Both gradients vanish almost everywhere on $\{u=0\}$. Since
		$\|\nabla v_{s_j}\|_{B_j,2}\leq1+\delta_j$,
		\begin{align*}
			\|\nabla v_{s_*}-e_*\|_{B_j,2}
			&\leq\|\nabla v_{s_*}-\nabla v_{s_j}\|_{B_j,2}+\delta_j+|e_j-e_*|\\
			&\leq 4C_1\,2^{-j}\delta_0(1+\delta_j)+\delta_j+|e_j-e_*|
			\leq C2^{-j}\delta_0 .
		\end{align*}
		For $r_{j+1}<r\leq r_j$,
		\[
		\|\nabla v_{s_*}-e_*\|_{B_r(X),2}
		\leq \left(\frac{r_j}{r}\right)^{n/2}\|\nabla v_{s_*}-e_*\|_{B_j,2}
		\leq C\rho^{-n/2}2^{-j}\delta_0 .
		\]
		This proves \eqref{eq:criterion-grad} for all radii.
		
		\emph{Uniform convergence at a zero.} Suppose that $u(X)=0$ and
		$u$ is locally Lipschitz near $X$. Put
		\[
		f(Z)=v_{s_*}(Z)-e_*\cdot(Z-X),\qquad
		F_j(Y)=\frac{f(X+r_jY)}{r_j},\qquad m_j=(F_j)_{B_1(0)} .
		\]
		Here $B_1(0)$ denotes the unit ball in the rescaled variables.
		By Poincar\'e's inequality, the change of variables $Z=X+r_jY$ and
		\eqref{eq:criterion-grad},
		\[
		\|F_j-m_j\|_{B_1(0),2}\leq C\|\nabla F_j\|_{B_1(0),2}
		=C\|\nabla f\|_{B_j,2}\leq C2^{-j}\delta_0 .
		\]
		For all sufficiently large $j$ and $Y,Z\in\overline B_1(0)$, a fixed
		local Lipschitz bound $A_X$ for $f$ gives
		\[
		|F_j(Y)-F_j(Z)|
		=\frac{|f(X+r_jY)-f(X+r_jZ)|}{r_j}\leq A_X|Y-Z| .
		\]
		If $|Y|\leq1/2$ and $0<\tau\leq1/2$, then $B_\tau(Y)\subseteq B_1(0)$.
		By Cauchy--Schwarz,
		\begin{align*}
			|F_j(Y)-m_j|
			&\leq |F_j(Y)-(F_j)_{B_\tau(Y)}|+|(F_j-m_j)_{B_\tau(Y)}|\\
			&\leq A_X\tau+\tau^{-n/2}\|F_j-m_j\|_{B_1(0),2}\\
			&\leq A_X\tau+C\tau^{-n/2}2^{-j}\delta_0 .
		\end{align*}
		Set $\beta=2/(n+2)$ and $\tau=2^{-1-\beta j}$. Since
		$1-n\beta/2=\beta$, we obtain
		\[
		\sup_{|Y|\leq1/2}|F_j(Y)-m_j|
		\leq \left(\frac{A_X}{2}+C2^{n/2}\delta_0\right)2^{-\beta j}
		=: C_X2^{-\beta j}.
		\]
		As $F_j(0)=0$, taking $Y=0$ gives $|m_j|\leq C_X2^{-\beta j}$.
		Thus $\sup_{|Y|\leq1/2}|F_j(Y)|\leq2C_X2^{-\beta j}$.
		
		For $r>0$ sufficiently small, choose $j$ with $r_{j+1}/2<r\leq r_j/2$.
		Then $r_j/r<2/\rho$ and $r/r_j\leq1/2$. With
		$\alpha=\beta\log2/\log(1/\rho)>0$ we have
		\begin{align*}
			\sup_{|Y|\leq1}\left|\frac{v_{s_*}(X+rY)}r-e_*\cdot Y\right|
			&=\frac{r_j}{r}\sup_{|Y|\leq1}
			\left|F_j\left(\frac r{r_j}Y\right)\right|\\
			&\leq\frac{4C_X}{\rho}\,2^{-\beta j}
			=\frac{4C_X}{\rho}\left(\frac{r_j}{r_0}\right)^\alpha\\
			&\leq\frac{4C_X}{\rho}
			\left(\frac{2r}{\rho r_0}\right)^\alpha .
		\end{align*}
		In dimension two this gives $\tau=2^{-1-j/2}$ and $\alpha=1/16$.
		Since $T_{s_*}$ is Lipschitz and positively homogeneous,
		\[
		\frac{u(X+rY)}r
		=T_{s_*}\left(\frac{v_{s_*}(X+rY)}r\right)
		\longrightarrow T_{s_*}(e_*\cdot Y)
		\]
		uniformly for $|Y|\leq1$. This proves \eqref{eq:blow}.
		In particular,
		\[
		\lim_{r\downarrow0}\frac{u(X+re_*)}{r}=a_+(s_*)>0,\qquad
		\lim_{r\downarrow0}\frac{u(X-re_*)}{r}=-a_-(s_*)<0 .
		\]
		Thus $X\in\partial\Omega^+(u)\cap\partial\Omega^-(u)$, and
		$a_\pm(s_*)>\lambda_\pm$ since $s_*>0$.
	\end{proof}
	
	\begin{remark}\label{rem:criterion-lip}
		If the initial bounds of Proposition~\ref{prop:criterion} hold at
		every center $X$ in an open set $V$ and $s_0=s_0(X)$ is locally bounded
		there, the iteration itself gives local Lipschitz continuity. Indeed,
		at a Lebesgue point $X$ of $|\nabla u|^2$ we have
		\[
		\|\nabla u\|_{B_j,2}
		\leq a_+(s_j)\|\nabla v_{s_j}\|_{B_j,2}
		\leq a_+(s_j)(1+\delta_j)\leq C s_0(X)
		\]
		because $s_j\leq2s_0(X)$ and $L\leq s_0(X)$. Letting $j\to\infty$
		gives $|\nabla u(X)|\leq C s_0(X)$ for almost every $X\in V$.
		Thus $u$ has a locally Lipschitz representative in $V$, and
		\eqref{eq:blow} applies at every zero in $V$.
	\end{remark}
	
	\subsection{The free boundary condition for comparison functions}
	
	We will use the following observation to pass from a two-plane limit
	to the viscosity inequalities. It also applies if one of the two
	normal derivatives of the comparison function vanishes.
	
	\begin{lemma} \label{lem:test}
		Let $V$ be continuous near $P\in\R^n$, $V(P)=0$. Suppose that for some
		$r_j\downarrow0$, $a,b>0$ and $\omega\in\mathbb S^{n-1}$, we have
		\begin{align*}
			\frac{V(P+r_j X)}{r_j}\longrightarrow
			H_{a,b,\omega}(X):=a(X\cdot\omega)^+-b(X\cdot\omega)^-
			\qquad\textnormal{for $|X|\leq1$.}
		\end{align*}
		Let $\phi$ be continuous and vanish on a $C^1$ hypersurface through $P$.
		Suppose that $\phi$ is $C^1$ up to it from each side, nonnegative
		on one side and nonpositive on the other. Let $m$ be the unit
		normal at $P$ toward the nonnegative side and set
		$A:=\partial_m\phi^+(P)$, $B:=\partial_{-m}\phi^-(P)$.
		By contact from below we mean $\phi\leq V$ near $P$, with equality
		at $P$, and similarly for contact from above with the reversed inequality.
		If $\phi$ touches $V$ at $P$, then $m=\omega$ and
		\begin{align*}
			A\leq a,\quad B\geq b &\qquad\textnormal{for contact from below,}\\
			A\geq a,\quad B\leq b &\qquad\textnormal{for contact from above.}
		\end{align*}
	\end{lemma}
	
	\begin{proof}
		Since $\phi$ vanishes on the hypersurface, its tangential derivatives
		vanish at $P$. The two gradients at $P$ are therefore $Am$ and $Bm$,
		respectively. For any $X$ with $m\cdot X\ne0$, the sign of $m\cdot X$
		determines the side containing $P+r_jX$ for all sufficiently large $j$.
		By Taylor's formula from that side,
		\begin{align*}
			\lim_{j\to\infty}\frac{\phi(P+r_jX)}{r_j}
			=A(m\cdot X)^+-B(m\cdot X)^-.
		\end{align*}
		For $m\cdot X=0$, both linear terms vanish and the limit is again zero.
		
		In the case of contact from below, we thus have
		$H_{A,B,m}(X)\leq H_{a,b,\omega}(X)$ on $\overline B_1$.
		If $m\ne\omega$, taking $X=(m-\omega)/|m-\omega|$ gives
		\begin{align*}
			m\cdot X=-\omega\cdot X=\frac{|m-\omega|}{2}>0,\qquad
			0\leq A\frac{|m-\omega|}{2}\leq-b\frac{|m-\omega|}{2}<0.
		\end{align*}
		Hence $m=\omega$. Taking $X=\omega$ and $X=-\omega$ now gives
		$A\leq a$ and $-B\leq-b$, respectively.
		For contact from above the order is reversed. If $m\ne\omega$, taking
		$X=(\omega-m)/|\omega-m|$ yields
		\begin{align*}
			0\geq-B\frac{|m-\omega|}{2}\geq a\frac{|m-\omega|}{2}>0.
		\end{align*}
		Thus $m=\omega$ and evaluation at $\pm\omega$ gives $A\geq a$ and $B\leq b$.
	\end{proof}
	
	\subsection{Rigidity under a linear growth bound}
	
	We next explain how a linear growth bound enters the classification
	when
	\begin{align*}
		\{U=0\}=\partial\Omega^+(U)=\partial\Omega^-(U).
	\end{align*}
	Suppose that $U$ is a sign-changing global minimizer with this property.
	By \eqref{eq:local} and~\cite[Proposition~2.1 and Lemma~2.5]{DPSV}, $U$ is locally Lipschitz
	and harmonic in both phases. In particular,
	$\operatorname{int}\{U\leq0\}=\{U<0\}$.
	The free boundary condition in the viscosity sense is
	\begin{align*}
		g_+=G_\Lambda(g_-),\qquad\textnormal{where}\qquad
		G_\Lambda(b):=\sqrt{\Lambda+b^2},\quad b\geq0.
	\end{align*}
	Here $g_+$ and $g_-$ denote the inward normal derivatives of $U^+$
	and $U^-$, respectively. Indeed, at any zero $P$, local Lipschitz continuity
	and $U(P)=0$ give a locally uniformly convergent subsequence of
	$U(P+rX)/r$ by the Arzel\`a--Ascoli theorem. Its limit is given by
	\eqref{eq:twoplane}. For a comparison function with slopes $A,B\geq0$
	touching $U$ at $P$, Lemma~\ref{lem:test} gives
	\begin{align*}
		A^2-B^2&\leq\alpha^2-\beta^2=\Lambda
		&&\textnormal{for contact from below,}\\
		A^2-B^2&\geq\alpha^2-\beta^2=\Lambda
		&&\textnormal{for contact from above.}
	\end{align*}
	Indeed, the tests in \cite[Definition~2.1]{DSgrad} and
	\cite[Definition~2.1]{DS} have the form $\phi=A\psi^+-B\psi^-$,
	where $A,B>0$, $\psi\in C^2$, $\psi(P)=0$ and $m:=\nabla\psi(P)$ is
	a unit vector. By the implicit function theorem, $\{\psi=0\}$ is
	a $C^2$ hypersurface near $P$. Since $\psi(P\pm tm)=\pm t+O(t^2)$,
	we have
	\begin{align*}
		\lim_{t\to0^+}\frac{\phi^+(P+tm)}t=A,\qquad
		\lim_{t\to0^+}\frac{\phi^-(P-tm)}t=B .
	\end{align*}
	Thus the two inequalities exclude precisely the strict violations
	of the free boundary condition in those definitions.
	
	Since $\Lambda>0$, $G_\Lambda$ is smooth, strictly increasing and
	unbounded on $[0,\infty)$. By a direct computation, we have
	\begin{align*}
		G_\Lambda'(b)=\frac{b}{\sqrt{\Lambda+b^2}}\longrightarrow1,
		\qquad\textnormal{and}\qquad
		G_\Lambda''(b)=\frac{\Lambda}{(\Lambda+b^2)^{3/2}}=O(b^{-3})
		\quad\textnormal{as $b\longrightarrow\infty$.}
	\end{align*}
	For any $R>0$, let $U_R(X):=\frac1R U(RX)$ for $X\in B_1$, where
	$B_R:=B_R(0)$. We have $\nabla U_R(X)=\nabla U(RX)$ almost everywhere
	and $\Delta U_R(X)=R\Delta U(RX)=0$ in each phase.
	Moreover, if $\phi$ touches $U_R$ at $X_0$, then $R\phi(\cdot/R)$ touches
	$U$ at $RX_0$ from the same side with the same slopes. Thus $U_R$
	satisfies the same free boundary condition. The gradient estimate of
	De Silva and Savin~\cite[Theorem~1.1]{DSgrad} gives
	\begin{align*}
		\|\nabla U\|_{L^\infty(B_{R/2})}
		&=\|\nabla U_R\|_{L^\infty(B_{1/2})}\\
		&\leq C\left(1+\|U_R\|_{L^\infty(B_1)}\right)
		=C\left(1+\frac{\|U\|_{L^\infty(B_R)}}{R}\right).
	\end{align*}
	Hence, if there exists some constant $K>0$ such that
	$\|U\|_{L^\infty(B_R)}\leq KR$ for all $R\geq1$, by letting
	$R\longrightarrow\infty$ we obtain $\|\nabla U\|_{L^\infty(\R^n)}
	\leq C(1+K)$. Hence $U$ is globally Lipschitz by the Sobolev
	inequality for $W^{1,\infty}$ on balls. Since the operator
	$F(N)=\operatorname{tr}N$ is uniformly elliptic, linear and homogeneous
	of degree one, and $U$ changes sign, the classification theorem of
	De Silva and Savin~\cite[Theorem~1.1]{DS} gives a two-plane solution.
	Its slopes satisfy the bounds in \eqref{eq:admissible} by taking the
	blow-up at any $P\in\Gamma(U)$.
	
	\subsection{Analyticity of the common free boundary}
	
	\begin{proposition}\label{prop:analytic}
		Let $u$ be a global minimizer of $J_n$ with at least one zero. Suppose
		that at each zero the limit \eqref{eq:blow} holds with $s_*>0$ and
		$|e_*|=1$. Then $\Gamma=\{u=0\}=\partial\{u>0\}=\partial\{u<0\}$ is
		locally real analytic. The function $u$ is smooth up to $\Gamma$ from
		each side. At every $P\in\Gamma$ the inward normal to $\{u>0\}$ is
		$e_*$ and the slopes satisfy $g_\pm(P)=a_\pm(s_*)>\lambda_\pm$.
	\end{proposition}
	
	\begin{proof}
		The two signs of the limit along $\pm e_*$ show that every zero
		is a two-phase point. The reverse inclusion follows from continuity.
		Let $P\in\Gamma$. By \eqref{eq:local}, $u$ is a local minimizer.
		
		Since $P$ is a two-phase point, by De Philippis, Spolaor and Velichkov~\cite[Theorem~1.1]{DPSV},
		both $\partial\{u>0\}$ and $\partial\{u<0\}$ are $C^{1,\alpha}$ graphs
		in a neighborhood of $P$ for some $0<\alpha<1$.
		Since every zero of $u$ is a two-phase point, the two graphs
		coincide in this neighborhood. In a sufficiently small cylinder
		the graph divides the cylinder into two connected open sets.
		Since $u$ has no zero in either of them and $P$ is a two-phase
		point, $u$ is positive in one of them and negative in the other.
		
		Let $\nu$ be the inward unit normal to $\{u>0\}$ at $P$. Choose a
		rotation $R$ with $Re_n=\nu$. In the coordinates $Y=R^T(X-P)$ the
		graph and its tangent plane at $P$ satisfy
		\[
		Y_n=f(Y'),\qquad f(0)=0,\qquad Df(0)=0 .
		\]
		The positive phase is above the graph. Take $r_P>0$ small enough
		that the graph description holds and $u$ is Lipschitz in $B_{r_P}(P)$.
		
		For any $0<r<r_P$, define
		\begin{align*}
			U_r(X):=\frac{u(P+rRX)}{r\sqrt{\Lambda}}
			\qquad\textnormal{for all $X\in B_1$.}
		\end{align*}
		The function $U_r$ is harmonic in both phases since $u$ is.
		Since every zero of $U_r$ is a limit point of $\{U_r>0\}$, we have
		$\operatorname{int}\{U_r\leq0\}=\{U_r<0\}$ in $B_1$.
		We now verify the free boundary condition for $U_r$.
		
		Fix $X_0\in B_1$ such that $U_r(X_0)=0$ and put $Q_0:=P+rRX_0$.
		Let $s_*$ and $e_*$ be the parameters in \eqref{eq:blow} at $Q_0$.
		For every $|X|\leq1$, we have
		\begin{align*}
			\lim_{\tau\to0^+}\frac{U_r(X_0+\tau X)}{\tau}
			&=\frac{1}{\sqrt{\Lambda}}\lim_{\tau\to0^+}
			\frac{u(Q_0+r\tau RX)}{r\tau}
			= H_{a,b,R^Te_*}(X),\\
			a&:=\frac{a_+(s_*)}{\sqrt{\Lambda}},\qquad
			b:=\frac{a_-(s_*)}{\sqrt{\Lambda}},\qquad
			a^2-b^2=\frac{\lambda_+^2-\lambda_-^2}{\Lambda}=1.
		\end{align*}
		
		We use the tests in \cite[Definitions~2.2 and~2.3]{DFS1}. If a
		comparison function $\phi$ touches $U_r$ from below at a point of
		$\partial\{\phi>0\}$, then $U_r=\phi=0$ there. It is therefore a
		two-phase point of $U_r$. If $\phi$ touches $U_r$ from above at a
		free boundary point of $U_r$, then $\phi=0$ there and $\phi$ is
		positive at positive points of $U_r$ arbitrarily close to it.
		Thus the contact point belongs to $\partial\{\phi>0\}$ in this
		case as well. Denote this common point by $X_0$.
		
		The function $\phi$ is $C^2$ up to its $C^2$ free boundary from
		both sides. Let $A,B$ be its inward slopes as in Lemma~\ref{lem:test}.
		Since $a,b>0$, that lemma gives
		\begin{align*}
			A\leq a=\sqrt{1+b^2}\leq\sqrt{1+B^2}
			&\qquad\textnormal{for contact from below,}\\
			A\geq a=\sqrt{1+b^2}\geq\sqrt{1+B^2}
			&\qquad\textnormal{for contact from above.}
		\end{align*}
		If $B=0$, contact from below is impossible since it would imply
		$B\geq b>0$. Thus when $B=0$ only contact from above is possible,
		and then $A\geq a>1=\sqrt{1+B^2}$.
		Hence $U_r$ satisfies the free boundary condition
		\begin{align*}
			\partial_{\nu_+}U_r^+=G(\partial_{\nu_-}U_r^-),
			\qquad\textnormal{where}\qquad G(b):=\sqrt{1+b^2},\quad b\geq0,
		\end{align*}
		in the viscosity sense. Here $\nu_\pm$ denote the inward unit normal
		vectors to the two phases of $U_r$.
		
		Notice that $G$ is real analytic and strictly increasing on
		$[0,\infty)$, $G(0)=1$ and $\displaystyle\lim_{b\longrightarrow\infty}G(b)=\infty$.
		Moreover, we have
		\begin{align*}
			\operatorname{Lip}(U_r;B_1)
			\leq\frac{1}{\sqrt{\Lambda}}\operatorname{Lip}(u;B_{r_P}(P))
			\qquad\textnormal{for all $0<r<r_P$.}
		\end{align*}
		Consequently, the constant $\eta_0>0$ in the flatness assumption
		of De Silva, Ferrari and Salsa~\cite[Theorem~1.1]{DFS} can be chosen
		independently of $r$.
		
		For any $|\xi|\le1$, the graph in the rescaled variables satisfies
		\begin{align}
			\frac{|f(r\xi)|}{r}
			&=\left|\int_0^1\big(Df(tr\xi)-Df(0)\big)\cdot\xi\,dt\right|\notag\\
			&\le [Df]_{C^{0,\alpha}}r^\alpha|\xi|^{1+\alpha}\int_0^1t^\alpha\,dt
			\le \frac{[Df]_{C^{0,\alpha}}}{1+\alpha}r^\alpha.\label{eq:graph}
		\end{align}
		
		Taking $r$ sufficiently small such that the right-hand side of
		\eqref{eq:graph} is less than $\eta_0$, we obtain
		\begin{align*}
			B_1\cap\{X_n\leq-\eta_0\}\subseteq B_1\cap\{U_r\leq0\}
			\subseteq B_1\cap\{X_n\leq\eta_0\}.
		\end{align*}
		
		One can also see this directly from the limit at $P$. Indeed, in
		these coordinates every fixed $X$ with $X_n>0$ eventually lies above
		the rescaled graph, by \eqref{eq:graph}. The negative half-space of
		the limit cannot meet $\{X_n>0\}$. Hence $R^Te_*=e_n$ at $P$.
		For $0<\eta<1$ the limit has absolute value at least
		$\min\{a,b\}\eta$ on $|X_n|\ge\eta$ in the closed unit ball,
		where $a,b$ are now the slopes at the origin. Uniform convergence
		there gives the same inclusions with $\eta$ in place of $\eta_0$.
		
		Since both right-hand sides in the equations for the two phases
		are identically zero, by~\cite[Theorem~1.1 and Corollary~1.2]{DFS},
		$\Gamma$ is real analytic in a neighborhood of $P$.
		Since $u$ is harmonic on each side of $\Gamma$ and $u=0$ on
		$\Gamma$, the local boundary regularity theorem for the Dirichlet
		problem~\cite[Theorem~6.19 and the remark following it]{GT} implies
		that $u$ is $C^{k+2,\alpha}$ up to $\Gamma$ from each side for any nonnegative integer $k$.
		
		Take $s_*$ and $e_*$ at $P$.
		In Lemma~\ref{lem:test}, take $V=\phi=u$ at $P$.
		Indeed, equality gives contact from both sides. Hence the normal
		$\nu$ pointing into $\{u>0\}$ equals $e_*$. By \eqref{eq:blow},
		taking $Y=\nu$ and $Y=-\nu$, respectively, we obtain
		\begin{align*}
			g_+(P)&=\lim_{r\longrightarrow0^+}\frac{u^+(P+r\nu)}r
			=a_+(s_*)=\sqrt{s_*^2+\lambda_+^2},\\
			g_-(P)&=\lim_{r\longrightarrow0^+}\frac{u^-(P-r\nu)}r
			=a_-(s_*)=\sqrt{s_*^2+\lambda_-^2}.
		\end{align*}
		
		Consequently $g_+^2-\lambda_+^2=g_-^2-\lambda_-^2=s_*^2>0$ at $P$.
	\end{proof}
	
	\subsection{Extension to higher dimensions}
	
	\begin{lemma}\label{lem:lift}
		Let $2\le d<n$. If $u$ is a global minimizer of $J_d$ in $\R^d$,
		then $U(p,z)=u(p)$ is a global minimizer of $J_n$ in $\R^n$.
		The phases and their boundaries are products with $\R^{n-d}$.
		If $u$ satisfies the assumptions of Proposition~\ref{prop:analytic},
		the same regularity and slope conclusions hold for $U$.
	\end{lemma}
	
	\begin{proof}
		For any $X=(p,z)\in\R^d\times\R^{n-d}$, let $U(p,z):=u(p)$.
		Then $U$ is locally Lipschitz continuous and
		$\nabla U(p,z)=(\nabla u(p),0)$ almost everywhere.
		We first show that $U$ is a global minimizer of \eqref{eq:energy}
		in $\R^n$. Let $B:=B_R^n((p_0,z_0))$ be any ball in $\R^n$ and
		$\psi\in H^1_0(B)$. Extend $\psi$ by zero outside $B$ and denote
		the resulting function by $\widetilde\psi$. Let
		\begin{align*}
			D:=B_{2R}^d(p_0),\qquad A:=B_{2R}^{n-d}(z_0),
			\qquad\textnormal{and}\qquad \psi_z(p):=\widetilde\psi(p,z).
		\end{align*}
		Choose $\psi_j\in C_c^\infty(B)$ such that $\psi_j\to\psi$ in
		$H^1(B)$ and extend each $\psi_j$ by zero. Each slice $\psi_j(\cdot,z)$
		belongs to $C_c^\infty(D)$. By Fubini's theorem, we have
		\begin{align*}
			&\int_A\left(\|\psi_j(\cdot,z)-\psi_z\|_{L^2(D)}^2
			+\|\nabla_p\psi_j(\cdot,z)-(\nabla_p\widetilde\psi)(\cdot,z)\|_{L^2(D)}^2\right)dz\\
			&\qquad\leq\|\psi_j-\psi\|_{H^1(B)}^2\longrightarrow0.
		\end{align*}
		Passing to a subsequence, the integrand tends to zero for almost every $z\in A$.
		For each such $z$ the slices are Cauchy in $H^1_0(D)$. By completeness,
		\begin{align*}
			\psi_z\in H^1_0(D),\qquad
			\nabla_p\psi_z=(\nabla_p\widetilde\psi)(\cdot,z).
		\end{align*}
		Hence, by minimality of $u$ in $D$, we obtain
		\begin{align*}
			J_d(u+\psi_z;D)\geq J_d(u;D)
			\qquad\textnormal{for almost every $z\in A$.}
		\end{align*}
		On the other hand, since $U$ is independent of $z$, we have
		\begin{align*}
			|\nabla(U+\widetilde\psi)(p,z)|^2
			=|\nabla_p(u+\psi_z)(p)|^2+|\nabla_z\widetilde\psi(p,z)|^2.
		\end{align*}
		Combining the above equality and inequality and using the fact that
		$\widetilde\psi$ and its weak gradient vanish almost everywhere outside
		$B$ by zero extension from $H^1_0(B)$, we have
		\begin{align*}
			J_n(U+\psi;B)-J_n(U;B)
			&=J_n(U+\widetilde\psi;D\times A)-J_n(U;D\times A)\\
			&=\int_A\big(J_d(u+\psi_z;D)-J_d(u;D)\big)\,dz
			+\int_B|\nabla_z\psi|^2\,dX\\
			&\geq0.
		\end{align*}
		This proves the minimizing property of $U$ for any $\psi\in H^1_0(B)$.
		
		The sets $\{\pm U>0\}$ and their boundaries are products because
		$U$ is constant in $z$. Such a product is path connected whenever
		its base is path connected. Under the assumptions of
		Proposition~\ref{prop:analytic}, let $\Gamma=\{u=0\}$.
		Then
		\begin{align*}
			\Gamma_U=\Gamma\times\R^{n-d},\qquad\textnormal{and}\qquad
			\Omega^\pm(U)=\{p\in\R^d:\ \pm u(p)>0\}\times\R^{n-d}.
		\end{align*}
		If $\Gamma$ is given locally by $Y_d=f(Y^{\prime})$,
		the same equation, independent of $z$, represents $\Gamma_U$.
		Thus $\Gamma_U$ is locally real analytic and coincides with both
		$\partial\Omega^+(U)$ and $\partial\Omega^-(U)$. At $(P,z)\in\Gamma_U$,
		the inward normals are $(\nu,0)$ and $(-\nu,0)$, respectively, and
		\begin{align*}
			\partial_{(\pm\nu,0)}U^\pm(P,z)
			=\lim_{r\to0^+}\frac{u^\pm(P\pm r\nu)}r=g_\pm(P).
		\end{align*}
		
		Finally, $\Delta U(p,z)=\Delta_p u(p)=0$ in each phase, and smoothness
		up to either side follows from that of $u$.
	\end{proof}
	
	\subsection{Stability under domain variations}
	
	\begin{lemma}\label{lem:stability}
		Every global minimizer $U$ of \eqref{eq:energy} is stationary and
		stable under compactly supported smooth domain variations.
	\end{lemma}
	
	\begin{proof}
		Let $\Phi_t$ be any smooth family of diffeomorphisms of $\R^n$ with
		$\Phi_0=\mathrm{Id}$ and $\Phi_t=\mathrm{Id}$ outside a fixed compact
		set $K$ for all sufficiently small $|t|$. Choose a ball $B$ with
		$K\Subset B$ and set
		\[
		U_t=U\circ\Phi_t^{-1},\qquad E(t)=J_n(U_t;B).
		\]
		We have $\Phi_t(B)=B$. By the Sobolev chain rule, $U_t\in H^1(B)$.
		Since $U_t=U$ near $\partial B$, we have $U_t-U\in H^1_0(B)$.
		Thus \eqref{eq:minimal} gives $E(t)\geq E(0)$ for both signs of $t$.
		
		To justify differentiation, put $A_t(X)=D\Phi_t(X)$. For small $|t|$,
		$\det A_t>0$. For almost every $X\in B$, we have
		\[
		U_t(\Phi_t(X))=U(X),\qquad
		\nabla U_t(\Phi_t(X))=A_t(X)^{-T}\nabla U(X).
		\]
		The change of variables $Y=\Phi_t(X)$ gives
		\[
		E(t)=\int_B\left(\left|A_t(X)^{-T}\nabla U(X)\right|^2
		+Q(U(X))\right)\det A_t(X)\,dX .
		\]
		The phase cost $Q(U(X))$ is now independent of $t$. For small $|t|$,
		both $A_t^{-1}$ and $\det A_t$ are uniformly bounded on $\overline B$,
		as are their first two derivatives in $t$. Thus the first two derivatives of
		the integrand are bounded in absolute value by $C(1+|\nabla U|^2)$,
		which belongs to $L^1(B)$. We may differentiate twice under the
		integral. Since $E$ has a minimum at zero, we obtain
		\[
		E'(0)=0,\qquad E''(0)\geq0.
		\]
		This proves stationarity and stability.
	\end{proof}
	
	\section{A global minimizer with exponential growth}\label{sec:exponential}
	
	We start the proof of Theorem~\ref{thm:main} in dimension two.
	First we minimize a relative energy on the infinite cylinder.
	We then prove that the periodic extension minimizes the Bernoulli
	energy against all compactly supported perturbations in the plane.
	
	\subsection{The harmonic function and the relative energy}
	
	Let $\Cyl:=\R\times\T$, where $\T:=\R/\ell\mathbb Z$ and $\ell:=2\pi$.
	In this section we use the harmonic function
	\begin{align*}
		H(x,y):=x+e^x\cos y\qquad\textnormal{for all $(x,y)\in\Cyl$.}
	\end{align*}
	Since $H(x,y)\leq x+1$ for $x<0$, we have $H(x,y)<0$ for $x<-1$.
	Also, $H(x,0)>0$ and $H(x,\pi)<0$ for $x>0$. We seek a minimizer
	with the same signs for large $|x|$. To keep its zeros away from
	the critical point of $H$ on the cylinder, we allow a vertical shift
	and use $H-t$. Proposition~\ref{prop:exist} will give a lower bound for $t$.
	
	Let $M$ and $c$ be two constants satisfying
	\begin{align} \label{eq:params}
		M\geq 1\qquad\textnormal{and}\qquad 0<c\leq\min\{1,\Lambda/8\}.
	\end{align}
	We consider functions of the form
	\begin{align} \label{eq:ansatz}
		u_{t,w}(x,y):=M\bigl(H(x,y)-t\bigr)+\frac{c}{M}x^++w(x,y).
	\end{align}
	For $w\in H^1_{\loc}(\Cyl)$, let
	\begin{align*}
		\bar w(x):=\frac{1}{\ell}\int_\T w(x,y)\,dy\qquad\textnormal{and}\qquad
		E:=\|\nabla w\|_{L^2(\Cyl)}.
	\end{align*}
	We say that $(t,w)$ is admissible if $t\in\R$, $w\in H^1_{\loc}(\Cyl)$, $E<\infty$ and $\bar w(0)=0$,
	where $\bar w(0)$ is the mean of the trace of $w$ on $\{0\}\times\T$. The last condition
	determines the additive constant in $w$, whereas $t$ is arbitrary.
	
	Since the Dirichlet integral of $H$ on $\Cyl$ is infinite, we first consider the Dirichlet
	integral of $w$. To estimate the contribution of the two phases, we compare $Q(u_{t,w})$ with
	the function
	\begin{align*}
		q_0(x,y):=\begin{cases}
			\lambda_-^2,&x<0,\\
			Q(\cos y),&x\geq0.
		\end{cases}
	\end{align*}
	For each admissible pair $(t,w)$, define
	\begin{align} \label{eq:fun}
		\F(t,w):=E^2+2c\ell t+\int_\Cyl\bigl(Q(u_{t,w})-q_0\bigr).
	\end{align}
	By Lemma~\ref{lem:tails} below, the last integral in \eqref{eq:fun} is absolutely convergent.
	
	We now explain why we have included the term $2c\ell t$ in \eqref{eq:fun}. Given any $\phi\in H^1(\Cyl)$
	with compact support, let
	\begin{align*}
		d:=\frac{1}{\ell}\int_\T\phi(0,y)\,dy,\qquad
		\widetilde t:=t-\frac{d}{M}\qquad\textnormal{and}\qquad
		\widetilde w:=w+\phi-d.
	\end{align*}
	Since $\overline{\widetilde w}(0)=0$ and $\nabla\widetilde w=\nabla w+\nabla\phi\in L^2(\Cyl)$,
	we know that $(\widetilde t,\widetilde w)$ is admissible. Here we do not require that
	$\widetilde w\in L^2(\Cyl)$. Moreover, since $-M\widetilde t+\widetilde w=-Mt+w+\phi$, by
	\eqref{eq:ansatz} we have $u_{\widetilde t,\widetilde w}=u_{t,w}+\phi$.
	
	Since $H$ is harmonic, by integration by parts we obtain
	\begin{align} \label{eq:flux}
		\int_\Cyl\nabla H\cdot\nabla\phi=0\qquad\textnormal{and}\qquad
		\int_\Cyl\nabla x^+\cdot\nabla\phi
		=\int_\T\int_0^\infty\partial_x\phi\,dx\,dy=-\ell d.
	\end{align}
	Indeed, for $\phi\in C_c^\infty(\Cyl)$ the second equality follows from the fundamental theorem
	of calculus. By approximation on a bounded cylinder and continuity of the trace, \eqref{eq:flux}
	holds for any $\phi$ as above.
	
	Given a bounded open interval $I\subseteq\R$, let $\Cyl_I:=I\times\T$ and denote by
	$J(v;\Cyl_I)$ the energy of $v$ in one period. Let $v:=u_{t,w}$ and choose $I$ such that
	$\operatorname{supp}\phi\Subset\Cyl_I$. By \eqref{eq:flux}, we have
	\begin{align*}
		2c\ell(\widetilde t-t)=-\frac{2c\ell d}{M}
		=2\int_{\Cyl_I}\nabla\left(MH+\frac{c}{M}x^+\right)\cdot\nabla\phi,
	\end{align*}
	which implies that
	\begin{align}
		\F(\widetilde t,\widetilde w)&-\F(t,w)\notag\\
		&=\int_{\Cyl_I}\bigl(2\nabla w\cdot\nabla\phi+|\nabla\phi|^2+Q(v+\phi)-Q(v)\bigr)
		-\frac{2c\ell d}{M}\notag\\
		&=J(v+\phi;\Cyl_I)-J(v;\Cyl_I).\label{eq:exact}
	\end{align}
	
	\subsection{Estimates at both ends of the cylinder}
	
	To prove that $\F$ attains its minimum, we estimate the integral in
	\eqref{eq:fun} for large $|x|$. We write $L=\lambda_+$.
	Until we fix $c$ in Proposition~\ref{prop:exist}, the constant $C$
	depends only on $\lambda_+$ and $\lambda_-$. The constant $C_c$ may
	also depend on $c$. Both are independent of $M$ and may vary from
	line to line.
	
	\begin{lemma} \label{lem:tails}
		Let $(t,w)$ be any admissible pair and $v:=u_{t,w}$. We have
		\begin{align}
			\int_{x\geq0}|Q(v)-q_0|&\leq C\bigl(1+\log(2+|t|+E/M)\bigr),\label{eq:right}\\
			\int_{x<-R}|Q(v)-q_0|&\leq\frac{4L^2 E^2}{M^2R^2}
			\qquad\textnormal{for all $R\geq\max\left\{4(1+|t|),\frac{16E^2}{\ell M^2}\right\}$.}\label{eq:left}
		\end{align}
		In particular, $Q(v)-q_0\in L^1(\Cyl)$. Moreover, given any $A_0>0$, we have
		\begin{align*}
			\lim_{R\longrightarrow\infty}\int_{|x|>R}|Q(v)-q_0|=0
		\end{align*}
		uniformly for all admissible pairs satisfying $|t|+E\leq A_0$ and all $M,c$ satisfying
		\eqref{eq:params}.
	\end{lemma}
	
	\begin{proof}
		To begin, we establish two estimates for $w$. Since $w\in H^1_{\loc}(\Cyl)$, by taking the
		weak derivative of $\bar w$ we have
		\begin{align*}
			\bar w'(x)=\frac{1}{\ell}\int_\T w_x(x,y)\,dy\qquad\textnormal{for almost every $x\in\R$.}
		\end{align*}
		In particular, $\bar w$ has a locally absolutely continuous representative.
		To identify its value at $0$, take smooth periodic $w_k\to w$ in
		$H^1((-1,1)\times\T)$. By the Cauchy--Schwarz inequality,
		\begin{align*}
			\ell\|\bar w_k-\bar w\|_{H^1(-1,1)}^2
			\leq\|w_k-w\|_{H^1((-1,1)\times\T)}^2\longrightarrow0.
		\end{align*}
		By the one-dimensional Sobolev embedding and the trace theorem on
		$(0,1)\times\T$, respectively, we obtain
		\begin{align*}
			\bar w(0)=\lim_{k\to\infty}\bar w_k(0)
			=\frac1\ell\int_\T w(0,y)\,dy=0.
		\end{align*}
		Hence the Cauchy--Schwarz inequality gives
		\begin{align*}
			\ell\int_\R|\bar w'|^2\leq\int_\Cyl|w_x|^2\leq E^2
			\qquad\textnormal{and}\qquad
			\ell|\bar w(x)|^2=\ell\left|\int_0^x\bar w'(s)\,ds\right|^2\leq |x|E^2.
		\end{align*}
		Since the first positive eigenvalue of $-\partial_{yy}$ on $\T$ is $1$, by the Poincar\'e
		inequality we have
		\begin{align} \label{eq:fluct}
			\int_\Cyl|w-\bar w|^2\leq\int_\Cyl|w_y|^2\leq E^2.
		\end{align}
		Combining the above estimates and using the fact that $\int_\T(w(x,y)-\bar w(x))\,dy=0$ for
		almost every $x\in\R$, for any bounded open interval $I$ we obtain
		\begin{align} \label{eq:strip}
			\int_{\Cyl_I}w^2=\int_{\Cyl_I}|w-\bar w|^2+\ell\int_I|\bar w|^2
			\leq\left(1+\int_I|x|\,dx\right)E^2.
		\end{align}
		
		\noindent (a) We first prove \eqref{eq:left}. For $R$ as in \eqref{eq:left}, we have
		\begin{align*}
			e^x+|t|\leq\frac{|x|}{4}\qquad\textnormal{and}\qquad
			|\bar w(x)|\leq E\sqrt{\frac{|x|}{\ell}}\leq\frac{M|x|}{4}
			\qquad\textnormal{for all $x<-R$.}
		\end{align*}
		Hence $M(H-t)+\bar w\leq-M|x|/2$ for all $x<-R$. On the other hand, if $x<-R$ and $Q(v)\neq q_0$,
		then $v\geq0$, which implies that $|w-\bar w|\geq M|x|/2$. By \eqref{eq:fluct}, we obtain
		\begin{align*}
			\int_{x<-R}|Q(v)-q_0|
			\leq\frac{4L^2}{M^2R^2}\int_{x<-R}|w-\bar w|^2
			\leq\frac{4L^2 E^2}{M^2R^2}.
		\end{align*}
		
		\noindent (b) We now prove \eqref{eq:right}. Let $A:=2+|t|+E/M$ and
		\begin{align*}
			B:=\{(x,y)\in\Cyl:x\geq0,\ |w(x,y)-\bar w(x)|>(M+E)e^{x/2}\}.
		\end{align*}
		For any $R\geq0$, by \eqref{eq:fluct}, we obtain
		\begin{align*}
			|B\cap\{x>R\}|&\leq\frac{e^{-R}}{(M+E)^2}
			\int_{x>R}|w-\bar w|^2\leq e^{-R}.
		\end{align*}
		Suppose that $x\geq0$, $(x,y)\notin B$ and $Q(v)\neq Q(\cos y)$.
		Then $v\cos y\leq0$. By \eqref{eq:ansatz} and the estimate of $\bar w$, we have
		\begin{align*}
			|\cos y|&\leq e^{-x}\left|\left(1+\frac c{M^2}\right)x-t+\frac wM\right|\\
			&\leq\left(2x+|t|+\frac EM\sqrt{\frac x\ell}\right)e^{-x}
			+\left(1+\frac EM\right)e^{-x/2}
			\leq 2A e^{-x/2},
		\end{align*}
		where we used $xe^{-x/2}\leq2/e<1$ and $\sqrt{x}\,e^{-x/2}\leq e^{-1/2}<1$.
		Since $\arcsin$ is convex on $[0,1]$, for any $b\geq0$ we have
		\begin{align} \label{eq:cosmeasure}
			|\{y\in\T:|\cos y|\leq b\}|=4\arcsin(\min\{1,b\})\leq\ell\min\{1,b\}.
		\end{align}
		It follows from Fubini's theorem that
		\begin{align} \label{eq:rhsum}
			\int_{x>R}|Q(v)-q_0|
			\leq L^2 e^{-R}+\ell L^2\int_R^\infty\min\{1,2Ae^{-x/2}\}\,dx.
		\end{align}
		Taking $R=0$ and splitting the last integral at $2\log(2A)$, we obtain
		\begin{align*}
			\int_0^\infty\min\{1,2Ae^{-x/2}\}\,dx
			&=2\log(2A)+2A\int_{2\log(2A)}^\infty e^{-x/2}\,dx\\
			&=2\log(2A)+2.
		\end{align*}
		This proves \eqref{eq:right}. For $|t|+E\leq A_0$, we have $A\leq2+A_0$.
		Thus for $R\geq\max\{4(1+A_0),16A_0^2/\ell\}$, by
		\eqref{eq:left} and \eqref{eq:rhsum}, we have
		\begin{align*}
			\int_{|x|>R}|Q(v)-q_0|
			\leq \frac{4L^2 A_0^2}{R^2}+L^2 e^{-R}
			+4\ell L^2(2+A_0)e^{-R/2}\longrightarrow0
		\end{align*}
		as $R\longrightarrow\infty$. The integral over any bounded cylinder is finite
		since $|Q(v)-q_0|\leq L^2$.
	\end{proof}
	
	\subsection{Coercivity of the relative energy}
	
	The term $2c\ell t$ tends to $-\infty$ as $t\to-\infty$. To control it,
	we estimate the area of the positive phase in $\{x<0\}$ from below.
	Each unit of this area adds $\Lambda>0$ to the relative phase cost.
	The estimate holds for every $E$. We keep the error $3E^2/M^2$
	in \eqref{eq:exception}. For large $M$, the term $E^2$ in \eqref{eq:fun}
	absorbs the resulting loss $3\Lambda E^2/M^2$.
	
	\begin{lemma} \label{lem:coercive}
		Let
		\begin{align*}
			a:=1-e^{-1},\qquad B:=3\Lambda+\frac{\lambda_-^2}{a^2}
			\qquad\textnormal{and}\qquad M_0:=\max\{1,\sqrt{2B}\}.
		\end{align*}
		For all $M\geq M_0$ and all admissible pairs $(t,w)$, we have
		\begin{align} \label{eq:coercive}
			\F(t,w)\geq\frac12 E^2+2c\ell t^+
			+\frac{\Lambda\ell}{4}t^--C\bigl(1+\log(2+|t|+E)\bigr).
		\end{align}
	\end{lemma}
	
	\begin{proof}
		Let $v:=u_{t,w}$, $P:=\{x<0,\ v>0\}$ and $Z:=\{x<0,\ v=0\}$. By Lemma~\ref{lem:tails},
		we know that $|P|<\infty$ and $|Z|<\infty$. Since $q_0=\lambda_-^2$ for all $x<0$, we have
		\begin{align} \label{eq:costleft}
			\int_{x<0}(Q(v)-q_0)=\Lambda|P|-\lambda_-^2|Z|.
		\end{align}
		
		We first estimate $|Z|$. The Sobolev truncation formulas
		in~\cite[Theorem~2.3 and Remarks~2.4]{K} give, for $f\in H^1_{\loc}$,
		\begin{align*}
			\nabla f^\pm=\pm\ind_{\{\pm f>0\}}\nabla f\quad\textnormal{a.e.}
			\qquad\textnormal{and}\qquad
			\nabla f=0\quad\textnormal{a.e. on $\{f=0\}$.}
		\end{align*}
		In particular, $v_x=0$ almost everywhere on $Z$, which implies that
		\begin{align*}
			|w_x|=M|1+e^x\cos y|\geq M(1-e^{-1})=Ma
			\qquad\textnormal{a.e. on $Z\cap\{x<-1\}$.}
		\end{align*}
		Since $|(-1,0)\times\T|=\ell$, we obtain
		\begin{align*}
			|Z|\leq\ell+\frac{1}{M^2a^2}\int_{x<-1}|w_x|^2
			\leq\ell+\frac{E^2}{M^2a^2}.
		\end{align*}
		
		We now estimate $|P|$. If $t\leq-4$, let $T:=-t$ and $S:=(-T/2,-1)\times\T$. Since $T\geq4$, we have
		\begin{align*}
			H(x,y)+T\geq\frac{T}{2}-e^{-1}\geq\frac{T}{4}
			\qquad\textnormal{for all $(x,y)\in S$.}
		\end{align*}
		Hence $|w|\geq MT/4$ on $S\setminus P$. On the other hand, by \eqref{eq:strip} we have
		\begin{align*}
			\int_S w^2\leq\left(1+\int_{-T/2}^0|x|\,dx\right)E^2
			=\left(1+\frac{T^2}{8}\right)E^2.
		\end{align*}
		By Chebyshev's inequality, we obtain
		\begin{align} \label{eq:exception}
			|S\setminus P|\leq\frac{16}{M^2T^2}\int_S w^2
			\leq\left(2+\frac{16}{T^2}\right)\frac{E^2}{M^2}
			\leq\frac{3E^2}{M^2}.
		\end{align}
		Since $|S|=\ell(T/2-1)$, by \eqref{eq:exception} we have $|P|\geq\ell(T/2-1)-3E^2/M^2$. If
		$t>-4$, then $t^-<4$ and $|P|\geq0$. Combining these two cases, we obtain
		\begin{align*}
			|P|\geq\ell\left(\frac{t^-}{2}-2\right)-\frac{3E^2}{M^2}
			\qquad\textnormal{for all $t\in\R$.}
		\end{align*}
		Plugging the above estimates for $|P|$ and $|Z|$ into \eqref{eq:costleft}, we have
		\begin{align*}
			\int_{x<0}(Q(v)-q_0)
			\geq\frac{\Lambda\ell}{2}t^--\ell(2\Lambda+\lambda_-^2)-B\frac{E^2}{M^2}.
		\end{align*}
		Since $t=t^+-t^-$ and $M\geq1$, by \eqref{eq:fun} and \eqref{eq:right} we obtain
		\begin{align*}
			\F(t,w)\geq\left(1-\frac{B}{M^2}\right)E^2+2c\ell t^+
			+\left(\frac{\Lambda}{2}-2c\right)\ell t^-
			-C\bigl(1+\log(2+|t|+E)\bigr).
		\end{align*}
		Since $M^2\geq2B$ and $2c\leq\Lambda/4$, \eqref{eq:coercive} follows.
	\end{proof}
	
	\subsection{Existence of a minimizer and the choice of the constants}
	
	For fixed $c>0$ satisfying \eqref{eq:params} and $M\ge M_0$,
	Lemma~\ref{lem:coercive} bounds both $|t|$ and $E$ along a minimizing
	sequence. By taking $c$ small, we also obtain a lower bound for $t$
	at every minimizer.
	
	\begin{proposition} \label{prop:exist}
		There exists some $c>0$ satisfying \eqref{eq:params} such that for all $M\geq M_0$, the
		functional $\F$ attains its minimum. Moreover, for any minimizer $(t,w)$, we have
		\begin{align} \label{eq:uniform}
			t>5\qquad\textnormal{and}\qquad t+\|\nabla w\|_{L^2(\Cyl)}\leq C_c,
		\end{align}
		where $C_c$ is independent of $M$.
	\end{proposition}
	
	\begin{proof}
		(a) We first show that $\F$ attains its minimum for any given $c$ satisfying
		\eqref{eq:params} and $M\geq M_0$. Let $C$ be the constant in Lemma~\ref{lem:coercive}
		and $d:=\min\{c\ell,\Lambda\ell/8\}$. Since $C\log z-dz$ attains its maximum at $z=C/d$, we
		have
		\begin{align*}
			C\log z\leq dz+C\log(C/d)-C\qquad\textnormal{for all $z>0$.}
		\end{align*}
		Taking $z=2+|t|+E$ in the above inequality and using the fact that $dE\leq E^2/4+d^2$, by
		\eqref{eq:coercive} we obtain
		\begin{align} \label{eq:sublevels}
			\F(t,w)\geq\frac14 E^2+c\ell t^++\frac18\Lambda\ell t^--C_c.
		\end{align}
		On the other hand, since $H(x,y)<0$ for all $x<-1$, by \eqref{eq:fun} and \eqref{eq:right}
		we have $\F(0,0)\leq\ell L^2+C(1+\log 2)$.
		
		Let $\{(t_k,w_k)\}_{k=1}^\infty$ be a minimizing sequence for $\F$. By \eqref{eq:sublevels},
		both $\{t_k\}$ and $\{\|\nabla w_k\|_{L^2(\Cyl)}\}$ are bounded. Hence by \eqref{eq:strip},
		$\{w_k\}$ is bounded in $H^1(\Cyl_I)$ for any bounded open interval $I$. Apply the
		Rellich compactness theorem on $(-j,j)\times\T$ for $j=1,2,\ldots$ and weak compactness
		to $\nabla w_k$ in $L^2(\Cyl)$. Taking a diagonal subsequence, we obtain
		\begin{align*}
			t_k&\longrightarrow t,\qquad w_k\rightharpoonup w\quad\textnormal{in $H^1_{\loc}(\Cyl)$},\qquad
			w_k\longrightarrow w\quad\textnormal{in $L^2_{\loc}(\Cyl)$},\\
			w_k&\longrightarrow w\quad\textnormal{a.e. in $\Cyl$},\qquad
			\nabla w_k\rightharpoonup\nabla w\quad\textnormal{in $L^2(\Cyl)$.}
		\end{align*}
		Indeed, if $\nabla w_k\rightharpoonup W$ in $L^2(\Cyl)$, then for any
		$\Phi\in C_c^\infty(\Cyl;\R^2)$ we have
		\begin{align*}
			\int_\Cyl W\cdot\Phi
			=-\lim_{k\to\infty}\int_\Cyl w_k\operatorname{div}\Phi
			=-\int_\Cyl w\operatorname{div}\Phi=\int_\Cyl\nabla w\cdot\Phi.
		\end{align*}
		Also, by the trace theorem on $(0,1)\times\T$,
		\begin{align*}
			|\bar h(0)|\leq\ell^{-1/2}\|h(0,\cdot)\|_{L^2(\T)}
			\leq C\|h\|_{H^1((0,1)\times\T)} .
		\end{align*}
		Thus $\bar w(0)=\lim_{k\to\infty}\bar w_k(0)=0$ by weak convergence.
		In particular, $(t,w)$ is admissible.
		
		Let $v_k:=u_{t_k,w_k}$, $v:=u_{t,w}$ and $D_R:=(-R,R)\times\T$. Since $Q(0)=0$, $Q$ is lower
		semicontinuous. Since $v_k\longrightarrow v$ almost everywhere in $\Cyl$ and $Q(v_k)\geq0$,
		by Fatou's lemma we obtain
		\begin{align*}
			\int_{D_R}(Q(v)-q_0)\leq\liminf_{k\longrightarrow\infty}\int_{D_R}(Q(v_k)-q_0)
			\qquad\textnormal{for all $R>0$.}
		\end{align*}
		Given any $\varepsilon>0$, by Lemma~\ref{lem:tails}, there exists some $R>0$
		sufficiently large such that
		\begin{align*}
			\int_{|x|>R}|Q(v)-q_0|\leq\varepsilon\qquad\textnormal{and}\qquad
			\int_{|x|>R}|Q(v_k)-q_0|\leq\varepsilon
			\qquad\textnormal{for all $k\geq1$.}
		\end{align*}
		Combining the above inequalities, we have
		\begin{align*}
			\int_\Cyl(Q(v)-q_0)\leq\liminf_{k\longrightarrow\infty}\int_\Cyl(Q(v_k)-q_0)+2\varepsilon.
		\end{align*}
		Letting $\varepsilon\longrightarrow0$ and using the weak lower semicontinuity of the $L^2$
		norm of the gradient, we obtain
		\begin{align*}
			\F(t,w)\leq\liminf_{k\longrightarrow\infty}\F(t_k,w_k)=\inf\F,
		\end{align*}
		which implies that $(t,w)$ is a minimizer of $\F$.
		
		\noindent (b) We now choose $c$ such that $t>5$ for any minimizer $(t,w)$. If $t\leq5$, then
		$|t|\leq5+t^-$. Since $2c\ell t^+\geq0$, by \eqref{eq:coercive} we have
		\begin{align*}
			\F(t,w)\geq\frac12 E^2+\frac14\Lambda\ell t^-
			-C\bigl(1+\log(7+t^-+E)\bigr)\geq-C_0.
		\end{align*}
		Here we used the estimate for $C\log z$ in part (a) with $d=\Lambda\ell/8$. In particular,
		$C_0$ is independent of both $c$ and $M$.
		
		On the other hand, consider $\F(T,0)$ for $T>0$ sufficiently large. Since
		$H(x,y)-T\leq1-T<0$ for all $x<0$, we have $Q(u_{T,0})=q_0$ for all $x<0$. By
		\eqref{eq:params} and \eqref{eq:ansatz}, we obtain
		\begin{align*}
			\frac{u_{T,0}(x,y)}{M}\leq2x+e^x-T\leq\log T+\sqrt T-T<0
			\qquad\textnormal{for all $0\leq x\leq\frac12\log T$.}
		\end{align*}
		Hence on this strip we have $Q(u_{T,0})-q_0=-\Lambda$ whenever $\cos y>0$. Since
		$|\{y\in\T:\cos y>0\}|=\ell/2$, we have
		\begin{align*}
			\int_{\{0\leq x\leq\frac12\log T,\ \cos y>0\}}(Q(u_{T,0})-q_0)
			=-\Lambda\cdot\frac{\ell}{2}\cdot\frac12\log T.
		\end{align*}
		For $x\geq0$, except on the set $\{\cos y=0\}$ of measure zero, if $Q(u_{T,0})>q_0$, then
		$\cos y<0$ and $u_{T,0}>0$, which implies that
		\begin{align*}
			e^x|\cos y|<\left(1+\frac{c}{M^2}\right)x-T\leq2x.
		\end{align*}
		By \eqref{eq:cosmeasure},
		the set of such $y$ has length at most $\ell\min\{1,2xe^{-x}\}$. Hence
		\begin{align*}
			\int_{x\geq0}\bigl(Q(u_{T,0})-q_0\bigr)^+
			\leq\Lambda\ell\int_0^\infty2xe^{-x}\,dx=2\Lambda\ell.
		\end{align*}
		Combining the above estimates with \eqref{eq:fun}, we obtain
		\begin{align} \label{eq:test}
			\F(T,0)\leq2c\ell T-\frac{\Lambda\ell}{4}\log T+2\Lambda\ell.
		\end{align}
		We first choose $T$ sufficiently large such that $-\frac{\Lambda\ell}{4}\log T+2\Lambda\ell<-C_0-1$.
		We then choose $c>0$ sufficiently small such that \eqref{eq:params} holds and $2c\ell T<1$.
		Both $T$ and $c$ are independent of $M$. By \eqref{eq:test}, for any minimizer $(t,w)$ we
		have $\F(t,w)\leq\F(T,0)<-C_0$, which implies that $t>5$.
		
		Finally, since $\F(t,w)\leq\F(0,0)\leq C$, by \eqref{eq:sublevels} we have $E^2/4+c\ell t\leq C+C_c$.
		Hence \eqref{eq:uniform} follows.
	\end{proof}
	
	\subsection{From the cylinder to the plane}
	
	Fix $c$ as in Proposition~\ref{prop:exist}. For $M\geq M_0$, let
	$(t,w)$ be a minimizer of $\F$ and set $u:=u_{t,w}$ as in
	\eqref{eq:ansatz}. We use $u$ and $w$ also for their periodic
	extensions to $\R^2$. For the rest of this section $C$ may depend
	on $c$ and $\lambda_\pm$, but is independent of $M$ and of the
	center of the disk under consideration.
	
	We first remove the periodicity restriction on competitors. The
	key identity is that sorting two functions in increasing order
	preserves the sum of their energies.
	
	\begin{proposition} \label{prop:plane}
		For any given disk $D\subset\R^2$, we have
		\begin{align*}
			J(u;D)\leq J(u+\psi;D)\qquad\textnormal{for all $\psi\in H^1_0(D)$.}
		\end{align*}
	\end{proposition}
	
	\begin{proof}
		By \eqref{eq:exact} and the minimality of $(t,w)$, for any bounded
		open interval $I$, we have
		\begin{align} \label{eq:cylmin}
			J(u;\Cyl_I)\leq J(u+\phi;\Cyl_I)
			\qquad\textnormal{for all $\phi\in H^1(\Cyl)$ with
				$\operatorname{supp}\phi\Subset\Cyl_I$.}
		\end{align}
		Fix $b\in\R$. For $h>0$, let $R_h:=I\times(b,b+h)$ and
		$\mathcal J_h(v):=J(v;R_h)$. We claim that for $h=2^k\ell$,
		$k=0,1,\ldots$, we have
		\begin{align} \label{eq:period}
			\mathcal J_h(u)\leq \mathcal J_h(v)
		\end{align}
		whenever $v\in H^1_{\loc}(\R^2)$ is $h$-periodic in $y$ and
		$v=u$ almost everywhere outside $K\times\R$ for some compact
		set $K\subset I$. For $h=\ell$, the difference $v-u$ defines
		a function in $H^1(\Cyl)$ supported in $K\times\T$.
		Indeed, the lifts in any two overlapping coordinate charts
		agree by periodicity, and its squared $H^1$ norm over one period
		is $\|v-u\|_{H^1(R_\ell)}^2$. Thus \eqref{eq:period} follows
		from \eqref{eq:cylmin}.
		
		Assume that \eqref{eq:period} holds for $h=2^k\ell$ and let $v$
		be a competitor of period $2h$. Set
		\begin{align*}
			v_h(x,y):=v(x,y+h),\qquad
			p:=\min\{v,v_h\},\qquad q:=\max\{v,v_h\}.
		\end{align*}
		Translation by $h$ interchanges $v$ and $v_h$. Hence $p$ and $q$
		are $h$-periodic. Both coincide with $u$ outside $K\times\R$
		since $u(x,y+h)=u(x,y)$. By the Sobolev truncation formulas
		in~\cite[Theorem~2.3 and Remarks~2.4]{K}, $p,q\in H^1_{\loc}(\R^2)$.
		More precisely, putting $A:=\{v>v_h\}$, we obtain
		\begin{align*}
			p=v-(v-v_h)^+,\qquad &\nabla p=\ind_{A^c}\nabla v+\ind_A\nabla v_h,\\
			q=v_h+(v-v_h)^+,\qquad &\nabla q=\ind_A\nabla v+\ind_{A^c}\nabla v_h.
		\end{align*}
		Since $\{p,q\}$ consists of the two values $v,v_h$ in increasing
		order, almost everywhere we have
		\begin{align*}
			|\nabla p|^2+|\nabla q|^2&=|\nabla v|^2+|\nabla v_h|^2,\\
			Q(p)+Q(q)&=Q(v)+Q(v_h).
		\end{align*}
		These identities include the set where $v=v_h=0$.
		Integrating over $R_h$ and using the induction hypothesis twice, we get
		\begin{align*}
			\mathcal J_{2h}(v)&=\mathcal J_h(v)+\mathcal J_h(v_h)
			=\mathcal J_h(p)+\mathcal J_h(q)\\
			&\geq 2\mathcal J_h(u)=\mathcal J_{2h}(u).
		\end{align*}
		This proves \eqref{eq:period} by induction.
		
		Finally, let $\psi\in H^1_0(D)$ and denote its zero extension by
		$\widetilde\psi\in H^1(\R^2)$. Choose $I$, $b$ and $h=2^k\ell$
		such that $\overline D\subset R_h$. Define
		\begin{align*}
			v(x,y):=u(x,y)+\sum_{j\in\mathbb Z}\widetilde\psi(x,y+jh).
		\end{align*}
		The sum is locally finite and $h$-periodic, and its support is
		contained in $K\times\R$, where $K$ is the projection of
		$\overline D$ onto the $x$-axis. Thus $v$ is admissible in
		\eqref{eq:period}. Only $j=0$ contributes in $R_h$. Since the
		zero extension and its gradient vanish almost everywhere off $D$,
		\begin{align*}
			J(u+\psi;D)-J(u;D)=\mathcal J_h(v)-\mathcal J_h(u)\geq0.\qedhere
		\end{align*}
	\end{proof}
	
	\subsection{Growth of the correction}
	
	By Proposition~\ref{prop:exist}, we have
	$\|\nabla w\|_{L^2(\Cyl)}\leq C$ for all $M\geq M_0$. In order to
	study the sign of $u(x,y)$, we need the following pointwise estimate
	of $w(x,y)$.
	
	\begin{lemma} \label{lem:growth}
		The function $u$ has a locally Lipschitz representative which is
		$\ell$-periodic in $y$ and harmonic in each of the two phases.
		Moreover, there exists some constant $C>0$, independent of $M$,
		such that
		\begin{align} \label{eq:wgrowth}
			|w(x,y)|\leq C(1+\sqrt{|x|})\qquad\textnormal{for all $(x,y)\in\R^2$.}
		\end{align}
	\end{lemma}
	
	\begin{proof}
		By Proposition~\ref{prop:plane} and \eqref{eq:local},
		$u$ is a local minimizer in the sense of~\cite{DPSV}.
		Hence by~\cite[Proposition~2.1 and Lemma~2.5]{DPSV},
		$u$ has a locally Lipschitz representative which is harmonic in
		each phase. Since this representative is continuous, it is
		$\ell$-periodic in $y$ everywhere. In what follows, we use this
		representative and define $w$ pointwise by \eqref{eq:ansatz}.
		
		We now prove \eqref{eq:wgrowth}. Define the function
		$g(x,y):=\frac{c}{M}x^++w(x,y)$. Since $2<\ell$, the projection
		of $B_1(P)$ onto $\Cyl$ is one-to-one for all $P\in\R^2$. Hence
		by \eqref{eq:uniform}, we have
		\begin{align} \label{eq:gunit}
			\|\nabla g\|_{L^2(B_1(P))}
			\leq E+\frac{c\sqrt{\pi}}{M}\leq C
			\qquad\textnormal{for all $P\in\R^2$.}
		\end{align}
		
		For any given $P\in\R^2$ and $0<r\leq1$, let $D:=B_r(P)$ and
		let $h$ be the harmonic function in $D$ such that $g-h\in H^1_0(D)$.
		Existence and uniqueness follow from
		the Lax--Milgram theorem and Poincar\'e's inequality, applied to
		\begin{align*}
			\int_D\nabla(h-g)\cdot\nabla\zeta=-\int_D\nabla g\cdot\nabla\zeta
			\qquad\textnormal{for all $\zeta\in H^1_0(D)$.}
		\end{align*}
		Thus $\Delta h=0$ in the distributional sense. By Weyl's lemma we take
		the smooth harmonic representative of $h$.
		Since $H$ is harmonic, the function $v:=M(H-t)+h$ is harmonic
		in $D$. Since $u-v=g-h\in H^1_0(D)$, we have
		$\int_D\nabla v\cdot\nabla(u-v)=0$. By
		Proposition~\ref{prop:plane}, we obtain
		\begin{align*}
			\int_D|\nabla(g-h)|^2
			&=\int_D\big(|\nabla u|^2-|\nabla v|^2\big)
			-2\int_D\nabla v\cdot\nabla(u-v)\\
			&\leq\int_D\big(Q(v)-Q(u)\big)\leq\pi L^2 r^2 .
		\end{align*}
		Hence by the Poincar\'e inequality,
		\begin{align*}
			\|g-h\|_{L^2(D)}\leq Cr\|\nabla(g-h)\|_{L^2(D)}\leq CLr^2 .
		\end{align*}
		
		Let $(f)_D:=|D|^{-1}\int_D f$ and $D':=B_{r/2}(P)$. By the
		mean value property, $(h)_{D'}=h(P)=(h)_D$, where the last
		equality follows by letting the radius increase to $r$ and using $h\in L^1(D)$.
		Consequently,
		\begin{align*}
			|(g)_D-(g)_{D'}|
			&=|(g-h)_D-(g-h)_{D'}|\\
			&\leq \big(|D|^{-1/2}+|D'|^{-1/2}\big)\|g-h\|_{L^2(D)}\\
			&\leq\frac{3}{\sqrt{\pi}\,r}\,CLr^2\leq Cr .
		\end{align*}
		Taking $r=2^{-k}$ in the above inequality and using the continuity
		of $g$ at $P$, we obtain
		\begin{align*}
			|g(P)-(g)_{B_1(P)}|
			&\leq\sum_{k=0}^{\infty}
			\left|(g)_{B_{2^{-k-1}}(P)}-(g)_{B_{2^{-k}}(P)}\right|\\
			&\leq C\sum_{k=0}^{\infty}2^{-k}\leq C .
		\end{align*}
		Since $x^+$ is Lipschitz continuous with Lipschitz constant $1$,
		we have $|w(P)-(w)_{B_1(P)}|\leq C+c/M\leq C$. For $P=(x,y)$,
		taking $I:=(x-1,x+1)$ in \eqref{eq:strip} yields
		\begin{align*}
			|w(P)|&\leq C+\pi^{-1/2}\|w\|_{L^2(\Cyl_I)}\\
			&\leq C+\pi^{-1/2}E
			\left(1+\int_{x-1}^{x+1}|s|\,ds\right)^{1/2}\\
			&\leq C(1+\sqrt{|x|}),
		\end{align*}
		which proves \eqref{eq:wgrowth}.
	\end{proof}
	
	\subsection{The location of the zeros}
	
	Although $\nabla H(0,\pi)=0$, the shift $t>5$ keeps the zeros of
	$u$ away from this point. For sufficiently large $M$, all zeros
	lie in $\{x>1\}$, where $|\nabla H(x,y)|\geq e-1$.
	
	\begin{proposition} \label{prop:zeros}
		For all sufficiently large $M$, we have the following properties.
		\begin{enumerate}[(a)]
			\item We have
			\begin{align} \label{eq:asymptotic}
				\lim_{x\longrightarrow+\infty}\sup_{y\in\R}
				|e^{-x}u(x,y)-M\cos y|=0.
			\end{align}
			\item The zero set of $u$ is nonempty, is contained in $\{x>1\}$
			and contains no complete straight line.
			\item For any $P=(\xi,\eta)$ satisfying $u(\xi,\eta)=0$, we have
			\begin{align} \label{eq:derivatives}
				|\nabla H(P)|\geq e^\xi-1\geq (1-e^{-1})e^\xi,\qquad
				\sup_{B_1(P)}|D^2H|\leq\sqrt{2}\,e^{\xi+1}.
			\end{align}
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		\noindent (a) For any fixed $M\geq M_0$, by \eqref{eq:ansatz}
		and Lemma~\ref{lem:growth}, we have
		\begin{align*}
			\sup_{y\in\R}|e^{-x}u(x,y)-M\cos y|
			&\leq e^{-x}\left(M(x+t)+\frac{cx}{M}+C(1+\sqrt{x})\right)
			\\
			&\longrightarrow0\qquad\textnormal{as $x\longrightarrow+\infty$.}
		\end{align*}
		In particular, $u(x,0)>0$ for all sufficiently large $x$.
		
		\noindent (b) Let $C_w$ be the constant in \eqref{eq:wgrowth}.
		Choose $M$ sufficiently large such that $C_w/M\leq1/4$ and
		$c/M^2\leq1/4$. Since $t>5$ by Proposition~\ref{prop:exist},
		we obtain
		\begin{align*}
			\frac{u(x,y)}{M}
			&=x+e^x\cos y-t+\frac{c}{M^2}x^++\frac{w(x,y)}{M}\\
			&\leq x+e^x\cos y-5+\frac14 x^++\frac14(1+\sqrt{|x|}).
		\end{align*}
		For $x<0$, we have $e^x\leq1$. For $0\leq x\leq1$, we have
		$e^x\leq e$ and $\sqrt{x}\leq1$. On the other hand, for $x\geq1$,
		we have $e^x=e\,e^{x-1}\geq e\,x\geq2x$. Combining these inequalities
		with $1+\sqrt{|x|}\leq2(1+|x|)$ when $x<0$ or $x\geq1$, we obtain
		\begin{align*}
			\frac{u(x,y)}{M}
			&\leq -|x|+1-5+\frac12(1+|x|)
			=-\frac72-\frac12|x|<0
			\qquad\textnormal{for $x<0$,}\\
			\frac{u(x,y)}{M}
			&\leq 1+e-5+\frac14+\frac12=e-\frac{13}{4}<0
			\qquad\textnormal{for $0\leq x\leq1$,}\\
			\frac{u(x,\pi)}{M}
			&\leq x-2x-5+\frac14 x+\frac12(1+x)
			=-\frac92-\frac14 x<0
			\qquad\textnormal{for $x\geq1$.}
		\end{align*}
		Since $u(1,0)<0$ and $u(x,0)>0$ for all sufficiently large $x$,
		by the intermediate value theorem, there exists some $x_0>1$ such
		that $u(x_0,0)=0$. Moreover, every nonvertical straight line
		intersects $\{x\leq1\}$, and every vertical straight line intersects
		$\{y=\pi\}$. Since $u$ is negative on both sets, we conclude that
		the zero set of $u$ contains no complete straight line.
		
		\noindent (c) By a direct computation, we have
		\begin{align*}
			\nabla H(x,y)&=(1,0)+e^x(\cos y,-\sin y),\\
			D^2H(x,y)&=e^x
			\begin{pmatrix}
				\cos y&-\sin y\\
				-\sin y&-\cos y
			\end{pmatrix},
			\qquad |D^2H(x,y)|^2=2e^{2x}.
		\end{align*}
		By part (b), if $u(\xi,\eta)=0$, then $\xi>1$. Hence
		$|\nabla H(\xi,\eta)|\geq e^\xi-1=e^\xi(1-e^{-\xi})
		\geq(1-e^{-1})e^\xi$. Since $x<\xi+1$ for all
		$(x,y)\in B_1(P)$, we obtain \eqref{eq:derivatives}.
	\end{proof}
	
	\subsection{Contact at every zero}
	
	\begin{proposition}\label{prop:limit}
		For all sufficiently large $M$, each zero $P$ of $u$ has a unique
		two-plane limit \eqref{eq:blow}, with $s_*\ge M|\nabla H(P)|/2>0$.
		In particular, $\{u=0\}=\partial\{u>0\}=\partial\{u<0\}$.
	\end{proposition}
	
	\begin{proof}
		Use the constants $L=\lambda_+$ and $K=2^{11}$ of
		Section~\ref{sec:contact} for $n=2$.
		
		Let $P:=(\xi,\eta)$ be any zero of $u$. By \eqref{eq:derivatives}, we can define
		\begin{align*}
			s_0:=M|\nabla H(P)|,\qquad e_0:=\frac{\nabla H(P)}{|\nabla H(P)|},\qquad
			D_0:=B_{r_0}(P),
		\end{align*}
		where $0<r_0<1/2$ will be chosen later.
		
		We can choose $r_0$ sufficiently small and $M$ sufficiently
		large, both independent of $P$, such that $s_0\geq2KL$ and $\delta_0:=\delta(s_0,e_0,D_0)\leq1/64$.
		
		In fact, since $\xi>1$, by \eqref{eq:derivatives} we have
		\begin{align*}
			s_0\geq M(\exp(1)-1),\qquad\textnormal{and}\qquad
			\frac{M}{s_0}\sup_{B_1(P)}|D^2H|
			\leq\frac{\sqrt{2}\,e^{\xi+1}}{(1-e^{-1})e^\xi}\leq C.
		\end{align*}
		Recall that $u=M(H-t)+g$, where $g=(c/M)x^++w$. Since $e_0=M\nabla H(P)/s_0$, by the mean
		value theorem and \eqref{eq:gunit} we obtain
		\begin{align*}
			\left\|\frac{\nabla u}{s_0}-e_0\right\|_{D_0,2}
			&\leq\frac{Mr_0}{s_0}\sup_{D_0}|D^2H|+
			\frac{\|\nabla g\|_{L^2(D_0)}}{\sqrt\pi\,s_0r_0}\\
			&\leq Cr_0+\frac{C}{s_0r_0}.
		\end{align*}
		Let $\mu_\pm:=s_0/a_\pm(s_0)$. A direct computation gives
		\begin{align*}
			0\leq1-\mu_\pm
			=\frac{\lambda_\pm^2}{a_\pm(s_0)(a_\pm(s_0)+s_0)}
			\leq\frac{L^2}{2s_0^2}.
		\end{align*}
		In applying the normalization we must also consider $\{u=0\}$.
		By the truncation formulas~\cite[Theorem~2.3 and Remarks~2.4]{K},
		for each $s>0$ we have almost everywhere
		\begin{align*}
			\nabla u&=\nabla u^+-\nabla u^-=\ind_{\{u\ne0\}}\nabla u,\\
			\nabla v_s&=\left(\frac{\ind_{\{u>0\}}}{a_+(s)}
			+\frac{\ind_{\{u<0\}}}{a_-(s)}\right)\nabla u.
		\end{align*}
		Thus both gradients vanish almost everywhere on $\{u=0\}$.
		Let $\mu:=\mu_\pm$ on $\{\pm u>0\}$ and $\mu:=\mu_+$ on $\{u=0\}$.
		Since $0<\mu\leq1$ and
		\begin{align*}
			\nabla v_{s_0}-e_0=\mu\left(\frac{\nabla u}{s_0}-e_0\right)+(\mu-1)e_0,
		\end{align*}
		the triangle inequality gives
		\begin{align*}
			\delta_0\leq Cr_0+\frac{C}{s_0r_0}+\frac{L^2}{2s_0^2}.
		\end{align*}
		The constant $C$ in this estimate is independent of $P$ and $M$.
		Increasing it to at least one, we take $r_0=(192C)^{-1}$. In addition
		to the lower bounds on $M$ already imposed, require that
		\begin{align*}
			M(\exp(1)-1)\geq\max\left\{2KL,\frac{192C}{r_0},\sqrt{96}\,L\right\}.
		\end{align*}
		Then $s_0\geq 2KL$, and for every zero $P$ the same choices give
		\begin{align*}
			\delta_0\leq\frac1{192}+\frac1{192}+\frac1{192}
			=\frac1{64}=:\varepsilon_0.
		\end{align*}
		
		Lemma~\ref{lem:growth} gives local Lipschitz continuity. We can now
		apply Proposition~\ref{prop:criterion} with center $X=P$ and initial
		ball $D_0$. It gives \eqref{eq:blow} and
		$s_*\ge s_0/2=M|\nabla H(P)|/2$. The limits along the two directions
		$\pm e_*$ have opposite signs. This proves the assertion.
	\end{proof}
	
	\subsection{Conclusion of the exponential construction}
	
	\begin{proof}[Proof of Theorem~\ref{thm:main}]
		Let $c$ be the constant given in Proposition~\ref{prop:exist}.
		Choose $M\geq M_0$ sufficiently large such that
		Proposition~\ref{prop:zeros} and
		Proposition~\ref{prop:limit} hold. Let $(t,w)$ be a minimizer
		of $\F$ and let $u$ be given by \eqref{eq:ansatz}.
		
		First take $n=2$. Let $U(x,y):=u(x,y)$. By Proposition~\ref{prop:plane},
		Lemma~\ref{lem:growth} and \eqref{eq:asymptotic}, we know
		that $u$ is a locally Lipschitz continuous global minimizer of $J$
		satisfying (I). Moreover, by Proposition~\ref{prop:zeros}
		and Proposition~\ref{prop:limit}, the set
		\begin{align*}
			\Gamma:=\{u=0\}=\partial\{u>0\}=\partial\{u<0\}
		\end{align*}
		is nonempty and contains no straight line.
		
		By Proposition~\ref{prop:analytic}, $\Gamma$ is locally real analytic
		and $u$ is smooth up to it on each side. At $P\in\Gamma$ we obtain
		\begin{align} \label{eq:slopes}
			g_+^2(P)-\lambda_+^2=g_-^2(P)-\lambda_-^2=s_*^2
			\geq\frac{M^2}{4}|\nabla H(P)|^2>0.
		\end{align}
		
		By \eqref{eq:slopes}, $g_\pm(P)>\lambda_\pm$ and $g_+^2(P)-g_-^2(P)=\Lambda$.
		
		For $n\ge3$ let $U(x,y,z)=u(x,y)$. Lemma~\ref{lem:lift} gives
		minimality, regularity and the slope identities. The limit in (I)
		is unchanged.
		
		We show that $\Gamma_U$ contains no affine hyperplane.
		Otherwise, there exist some $X_0\in\R^n$ and an $(n-1)$-dimensional
		linear subspace $V$ of $\R^n$ such that $X_0+V\subseteq\Gamma_U$.
		Let $\pi(p,z):=p$. Since $\dim\ker\pi=n-2$, we have
		\begin{align*}
			\dim\pi(V)=\dim V-\dim(V\cap\ker\pi)
			\geq(n-1)-(n-2)=1.
		\end{align*}
		Hence $\pi(X_0)+\pi(V)\subseteq\Gamma$ contains a straight line,
		which contradicts Proposition~\ref{prop:zeros}.
		
		To prove \textup{(IV)} in every dimension, choose $x_*>1$ such
		that $u(x_*,0)>0$. Such a choice is possible by \textup{(I)}.
		
		By the sign estimates in the proof of Proposition~\ref{prop:zeros}
		and periodicity, for every $k\in\mathbb Z$ we have
		\[
		u(x,(2k+1)\pi)<0\quad\text{for all }x\in\R,\qquad
		u(1,2k\pi)<0<u(x_*,2k\pi).
		\]
		By continuity, each slab $(2k-1)\pi<y<(2k+1)\pi$ contains
		a positive point and a zero of $U$. Since $U(X)=u(x,y)$, the
		function $U$ is negative on both bounding hyperplanes of every slab.
		The projection of a connected set onto the $y$-axis is an interval.
		No connected component of $\Omega^+(U)$ or $\Gamma_U$ can therefore
		meet two distinct slabs. Each set has infinitely many connected components.
	\end{proof}
	
	\section{Rigidity in the plane}\label{sec:planar}
	
	Let $u$ be a classical solution in $\R^2$. Write
	\[
	\Omega^\pm=\{\pm u>0\},\qquad
	S=\partial\Omega^+\cup\partial\Omega^-,\qquad
	\Gamma=\partial\Omega^+\cap\partial\Omega^- .
	\]
	Throughout this section $S$ is connected and $\Gamma\ne\varnothing$.
	We will prove Theorem~\ref{thm:planar} without using stability. First we
	obtain a lower bound for the gradient on each phase component. Then we
	use the jump condition to define a continuous function on the plane.
	
	\subsection{The boundary of a phase component}
	
	Fix a sign $\sigma\in\{+,-\}$ and a connected component $D$ of
	$\Omega^\sigma$. Put $v=u^\sigma$ on $D$ and $\lambda=\lambda_\sigma$.
	Then $v$ is positive and harmonic in $D$ and vanishes on $\partial D$.
	
	\begin{lemma}\label{lem:planar-side}
		The boundary of $D$ is a properly embedded copy of $\R$, and $D$ is
		one of its two complementary components. On the Riemann sphere, $D$
		is a Jordan domain with a single boundary point at infinity.
	\end{lemma}
	
	\begin{proof}
		The maximum principle excludes any bounded phase component. At a point
		of $\partial D\subset\partial\Omega^\sigma$, the local side occupied by
		$\Omega^\sigma$ is connected and meets $D$. Hence it lies in $D$. It
		follows that $\partial D$ is a closed smooth embedded one-dimensional
		manifold without boundary.
		
		Choose a connected component $L$ of $\partial D$. It is closed in the
		plane. By the classification of connected one-dimensional manifolds,
		$L$ is a simple closed curve or an embedded copy of $\R$. In the latter
		case the embedding is proper, since $L$ is closed and carries the
		subspace topology. Thus $L\cup\{\infty\}$ is a Jordan curve on the
		sphere.
		
		In either case the Jordan curve theorem gives two sides of $L$ in
		the plane. Let $A$ be the side containing $D$. The set $S\cap A$
		is relatively open in $S$. Its only possible limit points outside
		$A$ lie on $L$. Near each point of $L$ the entire local $A$-side
		lies in $D$, so it is disjoint from $S$. Thus $S\cap A$ is also
		relatively closed in $S$. Since $S$ is connected and $S\cap A$ misses
		$L\subset S$, it is empty. In particular $\partial D\cap A=\varnothing$.
		The set $D$ is open and closed in $A$, so $D=A$ and $\partial D=L$.
		
		If $L$ were a simple closed curve, $D$ would be its exterior. The
		opposite phase is nonempty since $\Gamma\ne\varnothing$. It would lie
		in the bounded interior of $L$, contrary to the maximum principle.
		This proves the lemma.
	\end{proof}
	
	\subsection{A lower gradient bound without a growth assumption}
	
	We use the half-plane estimate for derivatives of univalent functions
	that appears in Traizet's work on exceptional domains~\cite[Theorems~3--5]{Tr}.
	We give the argument to make the estimate at infinity explicit.
	
	\begin{lemma}\label{lem:planar-gradient}
		In $D$ we have
		\[
		G:=|\nabla v|\ge\lambda,\qquad
		h_D:=\log(G/\lambda)\quad\text{is harmonic}.
		\]
		If $G=\lambda$ everywhere on $\partial D$, then $G\equiv\lambda$ in $D$.
	\end{lemma}
	
	\begin{proof}
		Let $\mathbb H=\{z=x+iy:y>0\}$. By Lemma~\ref{lem:planar-side}, the
		Jordan--Schoenflies theorem, the Riemann mapping theorem and the
		Carath\'eodory boundary theorem, there is a conformal bijection
		$F:\mathbb H\to D$ that extends to a homeomorphism of the closures
		on the sphere, with $F(\infty)=\infty$. Indeed, a M\"obius transformation
		with pole in the other open side reduces the problem to a bounded Jordan
		domain. We can then precompose with a half-plane automorphism to send
		infinity to the required boundary point.
		
		The function $w=v\circ F$ is positive and harmonic in $\mathbb H$ and
		vanishes continuously on the real axis. For $z=x+iy\in\mathbb H$ and
		$R>|z|$, odd reflection and the Poisson formula on the disk give
		\[
		w(z)=\frac{1}{2\pi}\int_0^\pi K_R(z,\theta)w(Re^{i\theta})\,d\theta,
		\]
		where
		\begin{align*}
			K_R(z,\theta)
			&=\frac{R^2-|z|^2}{|Re^{i\theta}-z|^2}
			-\frac{R^2-|z|^2}{|Re^{-i\theta}-z|^2}\\
			&=\frac{4Ry(R^2-|z|^2)\sin\theta}
			{|Re^{i\theta}-z|^2|Re^{-i\theta}-z|^2}.
		\end{align*}
		After cancelling $\sin\theta$, the ratio $K_R(z,\theta)/K_R(i,\theta)$
		tends uniformly to $y$ for $0<\theta<\pi$, since each squared distance
		divided by $R^2$ tends uniformly to one. For $R>\max\{1,|z|\}$, positivity
		gives
		\[
		\inf_{0<\theta<\pi}\frac{K_R(z,\theta)}{K_R(i,\theta)}
		\le\frac{w(z)}{w(i)}
		\le\sup_{0<\theta<\pi}\frac{K_R(z,\theta)}{K_R(i,\theta)}.
		\]
		Letting $R\to\infty$ gives $w(z)=w(i)y$. Replacing $F(z)$ by
		$F(z/w(i))$ and using conformality, we have
		\[
		v(F(z))=y,\qquad G(F(z))|F'(z)|=1.
		\]
		In particular $G>0$ in $D$. Since $F'$ is holomorphic and never zero,
		\[
		q(z)=\log(\lambda|F'(z)|)=-h_D(F(z))
		\]
		is harmonic, and so is $h_D$. The right side extends $q$ continuously
		to every finite real point. Indeed, $G$ has a continuous trace equal to
		$g_\sigma\ge\lambda$ there in the boundary coordinates given by $F$.
		Thus $q\le0$ on the real axis. We must control the contribution from
		infinity.
		
		Put $T(z)=(z-i)/(z+i)$ and $f=F\circ T^{-1}$. For $\zeta=T(z)$ and
		$r=|\zeta|$, the Koebe distortion theorem on the unit disk gives
		\[
		\frac{1-r}{(1+r)^3}\le\frac{|f'(\zeta)|}{|f'(0)|}
		\le\frac{1+r}{(1-r)^3}.
		\]
		Since
		\[
		1-r^2=\frac{4y}{|z+i|^2},\qquad |T'(z)|=\frac{2}{|z+i|^2},
		\qquad |F'(z)|=|f'(\zeta)|\,|T'(z)|,
		\]
		there are positive constants $c,C$ depending on $F$ such that
		\[
		c\,\frac{y}{|z+i|^4}\le |F'(z)|\le C\,\frac{|z+i|^4}{y^3}.
		\]
		On $z=Re^{i\theta}$ with $R\ge2$ this yields
		\[
		\frac{c'\sin\theta}{R^3}\le |F'(Re^{i\theta})|
		\le\frac{C'R}{(\sin\theta)^3}.
		\]
		Hence
		\[
		|q(Re^{i\theta})|\le C_0+3\log R+3\log(1/\sin\theta).
		\]
		
		Use the kernel $K_R$ to extend $q^+$ on the upper semicircle
		harmonically to the upper half-disk, with zero data on the diameter.
		These data are continuous at the two endpoints because $q\le0$ on
		the real axis. The extension majorizes $q$ by the maximum principle.
		For fixed $z$ and $R>2|z|$, both distances in the denominator of
		$K_R$ are at least $R/2$. Thus $0\le K_R(z,\theta)\le C_z\sin\theta/R$.
		It follows that
		\begin{align*}
			q(z)&\le\frac{1}{2\pi}\int_0^\pi K_R(z,\theta)q^+(Re^{i\theta})\,d\theta\\
			&\le\frac{C_z}{R}\int_0^\pi
			\bigl(C_0+3\log R+3\log(1/\sin\theta)\bigr)\sin\theta\,d\theta
			\longrightarrow0 .
		\end{align*}
		The endpoint terms are integrable. Thus $h_D\ge0$. If $G=\lambda$ on
		the whole boundary of $D$, then $q=0$ on the real axis. Applying the
		same estimate to $-q$ gives $q\equiv0$.
	\end{proof}
	
	\subsection{Strict two-phase points}
	
	Let $\gamma$ parametrize $\partial D$ by arclength, with tangent
	$\tau$ and inward unit normal $n_D$. Local boundary regularity for
	harmonic functions with zero data on a smooth boundary gives $C^2$
	regularity of $v$ up to every finite boundary point. Thus $h_D$ is
	$C^1$ up to that boundary. Differentiating $v(\gamma)=0$ twice and
	using $\nabla v=G n_D$ gives
	\[
	0=D^2v[\tau,\tau]+G\,\gamma''\cdot n_D .
	\]
	Since $\Delta v=0$, we obtain
	\[
	\partial_{n_D}h_D
	=\frac{D^2v[n_D,n_D]}{G}
	=-\frac{D^2v[\tau,\tau]}{G}
	=\gamma''\cdot n_D .
	\]
	On an open common arc the inward normals are opposite. For the two
	adjacent components $D_+,D_-$ we therefore have
	\begin{equation}\label{eq:planar-flux}
		\partial_{\nu_+}h_{D_+}+\partial_{\nu_-}h_{D_-}=0 .
	\end{equation}
	
	\begin{lemma}\label{lem:planar-strict}
		The set $S_*=\{P\in\Gamma:g_+(P)>\lambda_+\}$ is either empty or all of $S$.
	\end{lemma}
	
	\begin{proof}
		By the jump condition both slope inequalities are strict on $S_*$.
		Near such a point, continuity on each phase boundary keeps both
		slopes strictly above their respective thresholds. Since every
		one-phase point has the threshold slope, the two boundaries agree
		locally. Hence $S_*$ is relatively open in $S$.
		
		Suppose $P_j\in S_*$ tends to $P\in S$. Since $\Gamma$ is closed,
		$P\in\Gamma$. Near $P$ each sign occupies a single local side of its
		boundary. Thus the same components $D_\pm$ are adjacent to $P$ and
		to all sufficiently late $P_j$. By \eqref{eq:planar-flux} the sum
		of the two inward derivatives is zero at $P_j$. By continuity from
		the respective sides, the sum is zero at $P$ as well. This passage
		to the limit uses the identity only on open common arcs.
		
		If $P\notin S_*$, both slopes at $P$ are at threshold. Each $h_{D_\pm}$
		is nonnegative and harmonic by Lemma~\ref{lem:planar-gradient}. It
		vanishes at $P$ and has positive trace at nearby $P_j$. Thus each
		function is positive in its component by the strong maximum principle.
		The Hopf boundary lemma at $P$, applied on both smooth sides, gives two
		strictly positive inward derivatives. This contradicts the zero sum.
		Hence $S_*$ is also relatively closed in $S$, which is connected.
	\end{proof}
	
	\subsection{A logarithmic cutoff and the two-plane formula}
	
	\begin{proof}[Proof of Theorem~\ref{thm:planar}]
		If $S_*=\varnothing$, every phase component has threshold data on
		its whole boundary. Lemma~\ref{lem:planar-gradient} gives a constant
		gradient magnitude throughout each component.
		
		By Lemma~\ref{lem:planar-strict}, the other case is $S_*=S$. The
		boundary of any fixed phase component is relatively closed in $S$
		and also relatively open there, since the two phase boundaries agree
		locally everywhere. It therefore equals $S$. By Lemma~\ref{lem:planar-side}
		and the presence of both signs, the two phases occupy the complementary
		sides of a single properly embedded curve.
		
		In the phase of sign $\sigma$, put
		\[
		p=G^2-\lambda_\sigma^2,\qquad k=\frac{1}{2G^2}.
		\]
		By Lemma~\ref{lem:planar-gradient} and the jump condition, $p$ is
		nonnegative and its two traces agree. It defines a continuous function
		on the plane. Since it is piecewise $C^1$ up to the interface with
		matching traces, $p\in H^1_{\mathrm{loc}}(\R^2)$. In each phase we
		have $\nabla p=2G\nabla G$, so
		\[
		0<k\le\frac{1}{2\lambda_-^2},\qquad k\nabla p=\nabla h_D .
		\]
		The value of $k$ on $S$ is immaterial. For every smooth compactly
		supported $\varphi$, harmonicity of $h_D$, integration by parts and
		\eqref{eq:planar-flux} give
		\[
		\int_{\R^2}k\nabla p\cdot\nabla\varphi\,dx
		=-\int_S\varphi
		\left(\partial_{\nu_+}h_{D_+}+\partial_{\nu_-}h_{D_-}\right)\,ds=0 .
		\]
		The minus sign comes from using inward normals. This identity extends
		by density to compactly supported $H^1$ tests since $k\nabla p$ is
		locally square integrable. For a compactly supported Lipschitz cutoff
		$\eta$, take $\varphi=\eta^2/(1+p)$. With $W=\log(1+p)$, the
		Cauchy--Schwarz inequality gives
		\begin{align*}
			\int_{\R^2} k\eta^2|\nabla W|^2\,dx
			&=2\int_{\R^2}k\eta\nabla W\cdot\nabla\eta\,dx\\
			&\le 2\left(\int_{\R^2}k\eta^2|\nabla W|^2\,dx\right)^{1/2}
			\left(\int_{\R^2}k|\nabla\eta|^2\,dx\right)^{1/2}.
		\end{align*}
		For $R>1$, choose
		\[
		\eta(x)=
		\begin{cases}
			1 & |x|\le R,\\
			\log(R^2/|x|)/\log R & R<|x|<R^2,\\
			0 & |x|\ge R^2 .
		\end{cases}
		\]
		Then
		\begin{align*}
			\int_{B_R}k|\nabla W|^2\,dx
			&\le4\int_{\R^2}k|\nabla\eta|^2\,dx\\
			&\le\frac{2}{\lambda_-^2}\int_R^{R^2}\frac{2\pi\,dr}{r(\log R)^2}
			=\frac{4\pi}{\lambda_-^2\log R}.
		\end{align*}
		For a fixed ball $B_r$ centered at the origin and $R>\max\{1,r\}$,
		the same upper bound holds for the integral over $B_r$. Letting
		$R\to\infty$ gives $\nabla W=0$ almost everywhere, since $k>0$
		almost everywhere. This step requires no uniform positive lower
		bound for $k$. Thus $p$ is constant and the gradient magnitude is
		constant in each phase in this case as well.
		
		In either case, harmonicity in $D$ gives
		\[
		0=\Delta|\nabla v|^2=2|D^2v|^2.
		\]
		Thus $v$ agrees in $D$ with a nonconstant affine function $\ell$.
		Since $D\subset\{\ell>0\}$ and $\partial D\subset\{\ell=0\}$, the set
		$D$ is open and closed in the connected half-plane $\{\ell>0\}$.
		Hence $D$ is that whole half-plane. At a common point, the two
		adjacent half-planes are disjoint and their boundary lines meet.
		They must be complementary. Taking $e$ to point into the positive
		phase, we obtain
		\[
		u(x)=a(x\cdot e-d)^+-b(x\cdot e-d)^-,
		\quad a\ge\lambda_+,\quad b\ge\lambda_-,\quad
		a^2-b^2=\lambda_+^2-\lambda_-^2 .
		\]
		The slope conditions follow from the boundary law. For every
		$P\in\Gamma$ we have $d=P\cdot e$, so this is \eqref{eq:globalplane}
		with $\nu=e$, $\alpha=a$ and $\beta=b$. This proves the theorem
		without any stability assumption.
	\end{proof}
	
	\begin{remark}\label{rem:planar-zero-set}
		Theorem~\ref{thm:planar} remains valid if we replace connectedness
		of $S$ by connectedness of the entire zero set $Z=\{u=0\}$ and
		retain the hypothesis $\Gamma\ne\varnothing$. In the proof of
		Lemma~\ref{lem:planar-side}, the local $A$-side lies in $D$, so it
		misses all of $Z$. Thus $Z\cap A$ is relatively open and closed in
		$Z$, and the same argument gives $D=A$. In the proof of
		Lemma~\ref{lem:planar-strict}, $S_*$ is relatively open in $Z$
		because the two phases occupy both local sides at a strict point.
		The proof of relative closedness is unchanged since $\Gamma$ is
		closed. Hence $S_*$ is empty or equals $Z$. In the latter case
		$S=Z$ and the same cutoff argument applies. In dimensions $n\ge3$,
		the examples of Theorem~\ref{thm:quartic} already have $S=Z=\Gamma$.
	\end{remark}
	
	\section{A global minimizer with connected free boundary}\label{sec:quartic}
	
	\subsection{The quartic level surface}\label{subsec:surface}
	We work first in $\R^3$ and write $P=P_4$ and $H=H_4$ as in
	\eqref{eq:model4}. Thus
	\[
	P(x)=\frac35|x|^4-\sum_{i=1}^3 x_i^4,\qquad H=P-1,\qquad \Sigma=\{P=1\}.
	\]
	We have $\Delta |x|^4=20|x|^2$ and $\Delta\sum_i x_i^4=12|x|^2$. Thus $P$ is
	harmonic. Also
	\[
	\partial_i P=4x_i\left(\frac35|x|^2-x_i^2\right).
	\]
	If $\nabla P(x)=0$ at $x\ne0$, each of the $k$ nonzero coordinates has square
	$3|x|^2/5$. Summing gives $3k=5$, which is impossible. By homogeneity and
	compactness,
	\[
	c|x|^3\le|\nabla P(x)|\le C|x|^3,\qquad |D^2P(x)|\le C|x|^2 .
	\]
	Write $q=P|_{\mathbb S^2}$. The set $\Sigma$ is the radial graph $\omega\mapsto
	q(\omega)^{-1/4}\omega$ over $\{q>0\}$. In each closed octant of the sphere, the
	map $\omega\mapsto t=(\omega_1^2,\omega_2^2,\omega_3^2)$ is a homeomorphism onto
	the simplex $t_i\ge0$, $\sum_i t_i=1$. In these variables the positive region is
	the convex set $\sum_i t_i^2<3/5$ in the simplex. Pieces in adjacent octants meet,
	since the midpoint of each edge has sum of squares $1/2$. Hence $\Sigma$ is path
	connected.
	
	At $q=0$ the radial derivative of $P$ vanishes, so the tangential gradient of $q$
	does not vanish there. In local coordinates with one coordinate equal to $q$, the
	singularity $|q|^{-3/4}$ is integrable. Polar integration gives, for $T>0$,
	\[
	|\{|P|\le T\}|=\frac{T^{3/4}}3\int_{\mathbb S^2}|q|^{-3/4}\,d\omega .
	\]
	The exceptional directions $q=0$ have surface measure zero. It follows that
	\[
	|\{|H|\le T\}|\le C(1+T)^{3/4},\qquad
	b:=\frac{\ind_{\{|H|>1\}}}{|H|}\in L^{6/5}(\R^3),
	\]
	where $b$ is set to zero on $|H|\le1$. Indeed, the integral of $b^{6/5}$ over
	$2^j<|H|\le2^{j+1}$ is bounded by $C2^{j(3/4-6/5)}$ for $j\ge0$. Degree four enters twice.
	The inequality $3/4<1$ gives integrability across the zero set of $q$
	on the sphere. The inequality $3/4<6/5$ makes the sum over $j$ converge.
	
	\subsection{Minimization near the quartic}\label{subsec:quartic-min}
	
	Put $L=\lambda_+$. For $M\ge1$ minimize
	\[
	\mathcal F_M(w)=\int_{\R^3}|\nabla w|^2\,dx+
	\int_{\R^3}\big[Q(MH+w)-Q(MH)\big]\,dx
	\]
	on $\mathcal D^{1,2}(\R^3)=\{w\in L^6(\R^3):\nabla w\in L^2(\R^3)\}$, with distributional gradients and norm $\|\nabla w\|_2$. A change of the
	phase cost requires $|w|\ge M|H|$. Thus
	\[
	|Q(MH+w)-Q(MH)|
	\le L^2\big(\ind_{\{|H|\le1\}}+M^{-1}b|w|\big).
	\]
	By H\"older's inequality and the Sobolev inequality $\|w\|_6\le C\|\nabla w\|_2$,
	\[
	\mathcal F_M(w)\ge\|\nabla w\|_2^2-C-C M^{-1}\|\nabla w\|_2 .
	\]
	Here and below constants may depend on the fixed costs and on $P$, but are
	independent of $M$ unless stated otherwise. On every bounded set in $\mathcal D^{1,2}$ the absolute integral of the volume difference outside $B_R$ tends to zero
	uniformly. Indeed, the preceding estimate bounds it by
	\[
	L^2\left(|\{|H|\le1\}\setminus B_R|+
	M^{-1}\|b\|_{L^{6/5}(\R^3\setminus B_R)}\|w\|_6\right).
	\]
	A minimizing sequence therefore has a weakly convergent subsequence in $\mathcal D^{1,2}$, with almost everywhere convergence by local $H^1$ compactness and a
	diagonal argument. On a fixed ball the volume difference is lower semicontinuous
	under this convergence by Fatou's lemma, since $Q$ is lower semicontinuous and the
	difference is bounded below by $-L^2$. The tail bound allows passage to the whole
	space. Weak lower semicontinuity of the Dirichlet integral gives a minimizer $w$.
	Since $\mathcal F_M(0)=0$, we have
	\[
	\|\nabla w\|_2+\|w\|_6\le C .
	\]
	Let $u=MH+w$. For $\phi\in H^1_0(B)$ extended by zero, $\phi\in\mathcal D^{1,2}$
	and harmonicity gives $\int_B\nabla H\cdot\nabla\phi=0$. Hence
	\[
	J_3(u+\phi;B)-J_3(u;B)=\mathcal F_M(w+\phi)-\mathcal F_M(w)\ge0 .
	\]
	This proves global minimality. We next prove a uniform bound for $w$. Let $h$ be
	its harmonic replacement on $B=B_r(X)$. Since $w-h\in H^1_0(B)$
	and $MH+h$ is harmonic, we have
	$\int_B\nabla(MH+h)\cdot\nabla(w-h)=0$. Comparison gives
	\begin{align*}
		\int_B|\nabla(w-h)|^2
		&=\int_B\bigl(|\nabla u|^2-|\nabla(MH+h)|^2\bigr)\\
		&\le\int_B\bigl(Q(MH+h)-Q(u)\bigr)\le L^2|B|.
	\end{align*}
	Write $m_r(X)=(w)_{B_r(X)}$ and $B'=B_{r/2}(X)$. The averages of
	$h$ on $B$ and $B'$ agree. Poincar\'e's inequality for $w-h$ yields
	\begin{align*}
		|m_r(X)-m_{r/2}(X)|
		&=|(w-h)_B-(w-h)_{B'}|\\
		&\le (1+2^{3/2})\|w-h\|_{B,2}
		\le Cr\|\nabla(w-h)\|_{B,2}\le C L r .
	\end{align*}
	The continuous functions $m_{2^{-j}}$ therefore converge uniformly.
	By Lebesgue differentiation the limit is a continuous representative
	of $w$. Since $|m_1(X)|\le |B_1|^{-1/6}\|w\|_6$, we get
	\begin{align*}
		\|u-MH\|_\infty=\|w\|_\infty
		&\le\sup_X |m_1(X)|+
		\sum_{j=0}^\infty\sup_X|m_{2^{-j}}(X)-m_{2^{-j-1}}(X)|\\
		&\le |B_1|^{-1/6}\|w\|_6+C L\sum_{j=0}^\infty2^{-j}\le C .
	\end{align*}
	The function $u$ is harmonic in each open phase by first variation with test
	functions supported there. For large $M$ every zero lies in $\{|H|<1/4\}$. Uniform
	closeness alone would allow several sheets of zeros. We now obtain a direction of
	crossing at every zero.
	
	\subsection{Uniform estimates throughout the band}\label{subsec:band}
	
	We apply Proposition~\ref{prop:criterion} with $n=3$.
	We need its gradient estimate at every center $X$ of the band $\mathcal B=\{|H|<1/2\}$. On this band
	$|X|\ge c>0$, since $P(X)>1/2$. The derivative estimates in Section~\ref{subsec:surface} give
	\[
	G_X:=|\nabla H(X)|\ge c,\qquad \sup_{B_1(X)}|D^2 H|\le C G_X .
	\]
	Start with $s_0=MG_X$ and $e_0=\nabla H(X)/G_X$. For $0<r_0<1$, the gradient bound
	on the correction in Section~\ref{subsec:quartic-min} gives
	\[
	\|\nabla u/s_0-e_0\|_{B_{r_0}(X),2}
	\le C r_0+\frac{C}{s_0r_0^{3/2}} .
	\]
	Multiplication of $\nabla u/s_0$ by $s_0/a_\pm(s_0)$ gives $\nabla v_{s_0}$ in the
	corresponding phase. Both gradients vanish almost everywhere on $\{u=0\}$. As
	$0\le1-s_0/a_\pm(s_0)\le L^2/(2s_0^2)$, the initial error satisfies
	\[
	\delta_0\le C r_0+\frac{C}{s_0r_0^{3/2}}+\frac{L^2}{2s_0^2}.
	\]
	Choose a fixed $r_0$ sufficiently small, then $M$ sufficiently large, to have
	$\delta_0\le1/64$ and $s_0\ge2KL$ uniformly in $X$. Increase $M$ also so that $u$
	has the sign of $H$ on $|H|\ge1/4$.
	
	Set $r_j=\rho^j r_0$ and
	$\delta_j=\|\nabla v_{s_j}-e_j\|_{B_{r_j}(X),2}$.
	The summation in Proposition~\ref{prop:criterion} gives, for every $N$,
	\[
	\sum_{j=0}^{N-1}
	\bigl(|\log(s_{j+1}/s_j)|+|e_{j+1}-e_j|\bigr)
	\le 4\delta_0\sum_{j=0}^{N-1}2^{-j}
	\le 8\delta_0\le \frac18 .
	\]
	In particular, $s_N\ge e^{-1/8}s_0>s_0/2\ge KL$. The resulting
	limits $s_*,e_*$ depend on the center. At every $X\in\mathcal B$
	we have
	\[
	s_0/2\le s_*\le2s_0,\qquad |e_*-e_0|\le1/8,\qquad
	\lim_{r\downarrow0}\|\nabla v_{s_*}-e_*\|_{B_r(X),2}=0 .
	\]
	Indeed, the ratios $a_\pm(s_j)/a_\pm(s_*)$ tend to one, so the gradient limit holds
	on $B_{r_j}(X)$. For intermediate radii the extra factor is at most $\rho^{-3/2}$.
	
	As in Remark~\ref{rem:criterion-lip}, these estimates give local Lipschitz continuity in $\mathcal B$. At a Lebesgue
	point of $\nabla u$ and $|\nabla u|^2$, taking the limit of the bounds
	\[
	\|\nabla u\|_{B_{r_j}(X),2}\le a_+(s_j)(1+\delta_j)\le C M G_X
	\]
	gives $|\nabla u(X)|\le C M G_X$ almost everywhere there. Thus $u$ is locally in
	$W^{1,\infty}$ in the band, and its continuous representative is locally Lipschitz.
	Off the band it is harmonic locally, since there are no zeros there.
	
	Now let $u(X)=0$. The functions $v_{s_*}(X+rY)/r$ are uniformly Lipschitz on the
	closed unit ball for all small $r$ and vanish at $Y=0$. Their gradients converge in
	$L^2$ to $e_*$. Every uniform subsequential limit is therefore $e_*\cdot Y$.
	Compactness and the identity $u=T_{s_*}(v_{s_*})$ yield
	\[
	\lim_{r\downarrow0}\frac{u(X+rY)}r
	=a_+(s_*)(e_*\cdot Y)^+-a_-(s_*)(e_*\cdot Y)^-
	\]
	uniformly for $|Y|\le1$. In particular, every zero is a two-phase point and
	$e_*\cdot\nabla H(X)>0$.
	
	\subsection{Monotonicity along the flow and connectedness}
	
	Let $\Psi(Y,t)$ solve
	\[
	\partial_t\Psi=\frac{\nabla H(\Psi)}{|\nabla H(\Psi)|^2},
	\qquad \Psi(Y,0)=Y\in\Sigma .
	\]
	Since $H(Y)=0$, the chain rule gives
	\[
	\frac{d}{dt}H(\Psi(Y,t))
	=\frac{\nabla H(\Psi(Y,t))\cdot\nabla H(\Psi(Y,t))}
	{|\nabla H(\Psi(Y,t))|^2}=1,\qquad H(\Psi(Y,t))=t .
	\]
	The field is smooth and bounded on $|H|\le3/4$, by Section~\ref{subsec:surface}
	and the lower bound on $|x|$ there. Thus the flow exists for $|t|\le1/2$, since it
	cannot escape to infinity in finite time or leave the larger band. Uniqueness and
	the backward flow identify $\Sigma\times[-1/2,1/2]$ diffeomorphically with
	$\{|H|\le1/2\}$. Indeed, if $\Phi_t$ denotes the flow starting
	at any point in the band, the inverse map is
	\[
	X\longmapsto\big(\Phi_{-H(X)}(X),H(X)\big),\qquad
	H(\Phi_{-H(X)}(X))=H(X)-H(X)=0 .
	\]
	
	Set $f_Y(t)=u(\Psi(Y,t))$. We claim that for every $Y\in\Sigma$,
	\begin{equation}\label{eq:flow-increase}
		f_Y(t)-f_Y(s)\ge \frac{127M}{256}(t-s)
		\qquad\text{whenever }-\tfrac12\le s<t\le\tfrac12 .
	\end{equation}
	
	Fix $-1/2<t<1/2$ and put $X=\Psi(Y,t)$. In the notation of Section~\ref{subsec:band},
	$G_X=|\nabla H(X)|$ and $e_0=\nabla H(X)/G_X$. Use the limits
	$s_*,e_*$ obtained at this particular center $X$. Since $e_0$ and
	$e_*$ are unit vectors,
	\[
	e_*\cdot e_0=1-\tfrac12|e_*-e_0|^2\ge\frac{127}{128},
	\qquad a_\pm(s_*)\ge s_*\ge\frac{M G_X}{2}.
	\]
	Also $\partial_t\Psi(Y,t)=e_0/G_X$.
	
	If $X\in\Omega^\sigma$, the function $u$ is harmonic near $X$.
	In this neighborhood $\nabla v_{s_*}=\nabla u/a_\sigma(s_*)$ is continuous.
	The limit of the mean square error in \eqref{eq:criterion-grad} therefore gives
	$\nabla u(X)=a_\sigma(s_*)e_*$. The chain rule yields
	\[
	f_Y'(t)=a_\sigma(s_*)\frac{e_*\cdot e_0}{G_X}
	\ge \frac{127M}{256}.
	\]
	
	If $u(X)=0$, we have
	\[
	\Psi(Y,t+h)=X+\frac{h}{G_X}e_0+o(|h|).
	\]
	Local Lipschitz continuity of $u$ allows us to drop the remainder
	when taking the difference quotient. Use \eqref{eq:blow} with
	$r=|h|/G_X$ and the direction $e_0$ for $h>0$ or $-e_0$ for $h<0$.
	Since $e_*\cdot e_0>0$, we get
	\[
	\begin{aligned}
		\lim_{h\downarrow0}\frac{f_Y(t+h)-f_Y(t)}{h}
		&=a_+(s_*)\frac{e_*\cdot e_0}{G_X}\ge\frac{127M}{256},\\
		\lim_{h\uparrow0}\frac{f_Y(t+h)-f_Y(t)}{h}
		&=a_-(s_*)\frac{e_*\cdot e_0}{G_X}\ge\frac{127M}{256}.
	\end{aligned}
	\]
	The two one-sided derivatives need not agree.
	
	For any $c<127M/256$, the continuous function $q\mapsto f_Y(q)-cq$
	has strictly positive right derivative at every interior time.
	On any interval $[s,t]\subset(-1/2,1/2)$ it can attain its maximum
	only at $t$, since at any earlier point it takes larger values
	immediately to the right. Thus $f_Y(t)-f_Y(s)\ge c(t-s)$.
	Letting $c\uparrow127M/256$ and using continuity at the two endpoints
	proves \eqref{eq:flow-increase}.
	
	By Section~\ref{subsec:band}, $f_Y(-1/2)<0<f_Y(1/2)$. Strict increase gives a unique root
	$\tau(Y)$. If $Y_j\to Y$ in $\Sigma$, every convergent subsequence of
	$\tau(Y_j)$ has limit $\tau(Y)$ by continuity of $u$ and $\Psi$ and
	uniqueness of the root. Compactness of $[-1/2,1/2]$ gives
	$\tau(Y_j)\to\tau(Y)$. All zeros lie in the band, so
	\[
	\Gamma=\{u=0\}=\{\Psi(Y,\tau(Y)):Y\in\Sigma\}.
	\]
	The inverse flow gives a continuous inverse to this parametrization.
	Hence the free boundary is homeomorphic to $\Sigma$ and is path connected.
	
	The inner region $\{H\le-1/2\}=\{P\le1/2\}$ is star-shaped about zero, since
	$P(tx)=t^4P(x)$ for $0\le t\le1$. The region $\{H\ge1/2\}=\{P\ge3/2\}$ is path
	connected. It is the image of $\{q>0\}\times[3/2,\infty)$ under
	$(\omega,l)\mapsto(l/q(\omega))^{1/4}\omega$. These two regions lie in the negative
	and positive phases, respectively. Every point of either phase in the band joins
	its corresponding region by a segment of a flow line in the same phase. This proves
	path connectedness of both phases.
	
	\subsection{Conclusion of the quartic construction}
	
	\begin{proof}[Proof of Theorem~\ref{thm:quartic}]
		In dimension three take $U=u=MH+w$ as above. The estimate for $w$
		gives \textup{(I)}. We have proved path connectedness of both phases
		and of their common boundary. By Section~\ref{subsec:band} every zero
		has the limit \eqref{eq:blow}. Proposition~\ref{prop:analytic} gives
		analyticity of the interface, smoothness from each side, and
		\[
		g_+^2-\lambda_+^2=g_-^2-\lambda_-^2=s_*^2
		\ge \frac{M^2G_X^2}{4}>0 \qquad (X\in\Gamma).
		\]
		If the zero set were an affine plane, its complement would consist
		of two half-spaces, one for each sign. Let $E_1,E_2,E_3$ be the
		standard basis of $\R^3$. For $i=1,2,3$ we have
		\[
		P(\pm E_i)=-\frac25,\qquad
		u(\pm t E_i)=M\left(-\frac25 t^4-1\right)+O(1)<0
		\quad\text{for large }t .
		\]
		No open half-space contains all six tails. Indeed, at least one
		coordinate of its normal is nonzero, and the corresponding two
		rays eventually lie on opposite sides. The same calculation also
		rules out linear growth.
		
		For $n>3$, set $U(y,z)=u(y)$. Lemma~\ref{lem:lift} with $d=3$ gives
		minimality and preserves the slopes and regularity. In particular,
		for the zero extension of $\phi\in H^1_0(B)$ to a larger product
		$D\times E$ as in the lemma,
		\[
		\begin{aligned}
			J_n(U+\phi;B)-J_n(U;B)
			&=\int_E\big[J_3(u+\phi(\cdot,z);D)-J_3(u;D)\big]\,dz\\
			&\quad+\int_{D\times E}|\nabla_z\phi|^2\,dy\,dz\ge0 .
		\end{aligned}
		\]
		The interface and the phases are products of connected sets with $\R^{n-3}$.
		The slopes are unchanged.
		
		An affine hyperplane equal to $\Gamma\times\R^{n-3}$ would have
		normal $(\nu,0)$ by invariance under translations in $z$. Its
		intersection with $\{z=0\}$ would make $\Gamma$ an affine plane in
		$\R^3$. This proves \textup{(II)} and \textup{(III)}.
	\end{proof}
	
	\begin{remark}[Behavior at large scales]
		By Remark~\ref{rem:two-plane-blowups}, linear rescaling at any
		free boundary point gives a two-plane limit at small scales. At large scales a different normalization
		gives a polynomial limit. In the variables of Theorem~\ref{thm:quartic},
		homogeneity of $P$ and the bound in part~(I) give
		\[
		\sup_{(y,z)\in\R^n}
		\left|\frac{U(Ry,Rz)}{M R^4}-P(y)\right|
		\le \frac{1+C/M}{R^4}.
		\]
		Here $U=u$ in dimension three. In particular, the failure of rigidity
		already occurs for solutions of polynomial growth.
	\end{remark}

	\section*{Acknowledgments}
	M.~Zhao acknowledges support from the National Natural Science Foundation of
	China (Grant No.~12531010) and by the Sichuan Province Science and
	Technology Program (Grant No.~2025ZYD0157).
	
	\smallskip
	\noindent\textbf{Declaration of AI usage.}
	ChatGPT 6.3 Astra was used to help explore the proof.
	ChatGPT also helped combine the arguments and edit the exposition.
	The authors take full responsibility for the contents of the paper.

\end{document}